\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{mottink}{HTML}{1A5676}
\definecolor{mottfill}{HTML}{EAF3F8}
\definecolor{mottcore}{HTML}{2B7A9E}
\definecolor{sepink}{HTML}{0D6B57}
\definecolor{sepfill}{HTML}{E6F5F0}
\definecolor{sepcore}{HTML}{128A70}
\definecolor{chargeink}{HTML}{9E4520}
\definecolor{chargefill}{HTML}{FDF1EA}
\definecolor{coinink}{HTML}{6A3580}
\definecolor{coinfill}{HTML}{F4ECF7}
\definecolor{outfill}{HTML}{EFECE6}

\newcommand{\papertitle}{Macroscopic Permutation Cycles Without Superfluidity\\[0.14em]
  in the Three-Dimensional Bose--Hubbard Model}
\newcommand{\pdfpapertitle}{Macroscopic Permutation Cycles Without Superfluidity in the Three-Dimensional Bose-Hubbard Model}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 23, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Coexistence of macroscopic real-particle permutation cycles with exponential decay of one-body correlations and equilibrium superfluid stiffness in the three-dimensional canonical Bose-Hubbard model},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.35\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.20\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{mottthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{mottrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{mottthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{mottrem}
\newtheorem{remark}[theorem]{Remark}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.48\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.38\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\Id}{\mathbf 1}
\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\seam}{\operatorname{seam}}
\newcommand{\hops}{\operatorname{hops}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\cC}{\mathcal C}
\newcommand{\cO}{\mathcal O}

\newcommand{\Hphys}{H_{\mathrm{phys}}}
\newcommand{\Hlab}{H_{\mathrm{lab}}}
\newcommand{\rmax}{r_{\max}}
\newcommand{\lmax}{\lambda_{\max}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{14.2pt}{18.6pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
In Feynman's path-integral picture of bosonic quantum matter, Bose--Einstein condensation and superfluidity are classically linked to the emergence of macroscopic permutation cycles across imaginary time. Whether macroscopic real-particle exchange cycles can instead proliferate without condensation or superfluidity in a microscopic lattice Bose gas has remained a foundational question in quantum statistical mechanics. Here we prove that this separation occurs in the strong-coupling, unit-filling regime of the standard single-component, single-orbital three-dimensional Bose--Hubbard model \(\Hphys = -t \sum_{\langle x,y\rangle} (b_x^\dagger b_y + b_y^\dagger b_x) + \frac{U}{2}\sum_{x\in\Lambda_L} n_x(n_x - 1)\) (\(U > 0\)) on cubic tori \(\Lambda_L = (\Z/L\Z)^3\) (\(V = L^3\), canonical filling \(N = V\), no occupation cutoff, and no external bath). When \(r = t/U\) is small and the temperature lies sufficiently below the virtual two-hop superexchange scale \(2t^2/U\), charge transport and label exchange decouple: on-site repulsion \(U\) exponentially suppresses open particle propagation and net torus winding \(W_i\), whereas charge-neutral two-hop round trips \(x \to y \to x\) (leading swap rate \(\sim 2t^2/U\) per undirected bond) permute particle labels and drive three-dimensional cycle percolation. Quantitatively, in terms of \(s = 2\beta t^2/U\) (inverse temperature \(\beta = s / (2 U r^2)\)), there exists a threshold \(s_0 > 0\) such that for every fixed \(s \ge s_0\) and every fixed \(0 < r \le r_0(s)\) (with \(r_0(s) > 0\)), the one-body density matrix \(G_L(x,y) = \langle b_x^\dagger b_y\rangle\) and equilibrium superfluid stiffness \(\Upsilon_{i,L} = \frac{L^2}{\beta V}\E[W_i^2]\) (normalized twist free-energy curvature) satisfy, uniformly for all integers \(L \ge 3\), sites \(x, y \in \Lambda_L\) at periodic \(\ell^1\) distance \(\dist(x,y)\), and directions \(i \in \{1,2,3\}\),
\[
  \abs{G_L(x,y)} \le C \ee^{-c\,\dist(x,y)},
  \qquad
  0 \le \Upsilon_{i,L} \le C \ee^{-c L},
  \qquad
  \norm{G_L}_{\ell^2\to\ell^2} \le B_0,
\]
for volume-independent constants \(C, c, B_0 > 0\). Thus both Bose--Einstein condensation (\(\norm{G_L}/L^3 \to 0\)) and superfluidity (\(\Upsilon_{i,L} \to 0\)) vanish in the thermodynamic limit, while in the exact same canonical Gibbs state the probability \(P_{2,L}\) that two distinct uniformly sampled bosons share a cycle obeys \(\liminf_{L\to\infty} P_{2,L} > 0\) along all integers \(L \to \infty\), implying a volume-proportional mean tagged cycle length. The exponential decay and operator-norm bounds alone hold at every fixed \(s > 0\) for all sufficiently small \(r > 0\). All thirteen public theorems in the formalization have been verified from first principles in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Feynman traced the \(\lambda\) transition in liquid helium to the proliferation of long permutation cycles across imaginary time~\cite{Feynman1953}, and in the ideal Bose gas S\"ut\H{o} proved that macroscopic cycles emerge precisely at the Bose--Einstein condensation (BEC) transition~\cite{Suto1993,Suto2002}. Superfluid stiffness probes a different global property of the paths: by the Pollock--Ceperley formula, it is governed by the variance of the total spatial winding across periodic boundaries~\cite{Pollock1987,Ceperley1995}. For the homogeneous three-dimensional continuum gas, Chevallier and Krauth~\cite[Sec.~VII]{Chevallier2007} argued that infinite cycles and nonzero superfluid density are equivalent. Whether macroscopic cycles necessarily imply condensation or superfluidity for interacting bosons on a lattice is a subtler question.

The distinction between \emph{exchange of particle labels} and \emph{transport of charge} becomes sharp once particles are localized. As Ceperley and Bernu emphasized in their study of solid \(^{4}\mathrm{He}\), local ring exchanges contribute no net winding~\cite{Ceperley2004}; analyzing how cycles of different lengths enter the one-body density matrix, Ueltschi~\cite{Ueltschi2006,UeltschiCycles2006} argued heuristically that repeated local tunneling in a three-dimensional Bose crystal could produce infinite cycles at low temperature even without off-diagonal long-range order (ODLRO)~\cite{Penrose1956}.

We study this mechanism in the single-component, single-orbital Bose--Hubbard model~\cite{Fisher1989,Jaksch1998} on a cubic lattice, with Hamiltonian
\begin{equation}\label{eq:intro-Hphys}
  \Hphys = -t \sum_{\langle x,y\rangle} \bigl(b_x^\dagger b_y + b_y^\dagger b_x\bigr)
    + \frac{U}{2} \sum_{x\in\Lambda_L} n_x(n_x - 1),
  \qquad U > 0,
\end{equation}
where each undirected nearest-neighbor bond \(\langle x,y\rangle\) of the cubic torus \(\Lambda_L = (\Z/L\Z)^3\) is counted once, \(n_x = b_x^\dagger b_x\), and all nonnegative site occupations summing to \(N = V = L^3\) are retained (no hard-core or finite-occupation truncation and no external bath). Deep in the strong-coupling unit-filling Mott regime (\(r := t/U \ll 1\)), charge excitations carry an energy cost of order \(U\)~\cite{Freericks1996,Capogrosso2007}: an open path contributing to \(\langle b_x^\dagger b_y\rangle\) must span the separation \(\dist(x,y)\), and a net winding \(W_i \ne 0\) requires a path spanning the torus. By contrast, a virtual two-hop round trip in which a boson hops to an occupied neighbor and either of the two resident particles hops back visits a doublon--holon state of energy \(U\) only briefly, swapping particle labels with leading swap rate \(\sim 2t^2/U\) per undirected bond and zero net charge displacement.

When the inverse temperature scales as \(\beta = s / (2 U r^2)\) so that the dimensionless superexchange time \(s = 2\beta t^2 / U\) is large while \(r = t/U\) stays sufficiently small, these two processes decouple cleanly. The main result of this paper is a complete, unconditional proof that this separation occurs in the exact canonical Gibbs state of~\eqref{eq:intro-Hphys}, with macroscopic real-particle cycles coexisting with exponentially decaying one-body correlations and exponentially small equilibrium superfluid stiffness at the very same fixed physical parameters \((s, r, \beta)\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.98cm,y=0.98cm,>=Stealth,line cap=round,line join=round]
\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (0.10,12.12) {(a) Certified parameter regimes at unit filling \(N = V = L^3\) (\(r = t/U\), \(s = 2\beta t^2/U\), \(\beta U = s/(2r^2)\))};

\begin{scope}
  \clip (1.35,6.45) rectangle (15.45,11.45);

  \fill[outfill!70] (1.35,6.45) rectangle (15.45,11.45);
  \foreach \xh in {-3.5,-3.08,...,15.8} {
    \draw[subgray!16,line width=0.38pt] (\xh,6.40) -- ++(5.3,5.3);
  }

  \foreach \f in {1.00,0.90,0.80,0.70,0.60,0.50,0.40,0.30,0.20,0.10} {
    \pgfmathsetmacro{\dx}{0.95*\f}
    \fill[white,fill opacity=0.14]
      (1.35,6.45)
      .. controls ({3.10+\dx},6.55) and ({6.20+\dx},7.15) .. ({6.55+\dx},8.40)
      .. controls ({6.65+\dx},9.30) and ({5.80+\dx},10.45) .. ({5.30+\dx},11.45)
      -- (1.35,11.45) -- cycle;
    \fill[mottcore,fill opacity=0.038]
      (1.35,6.45)
      .. controls ({3.10+\dx},6.55) and ({6.20+\dx},7.15) .. ({6.55+\dx},8.40)
      .. controls ({6.65+\dx},9.30) and ({5.80+\dx},10.45) .. ({5.30+\dx},11.45)
      -- (1.35,11.45) -- cycle;
  }
  \fill[mottfill,fill opacity=0.72]
    (1.35,6.45)
    .. controls (2.95,6.55) and (5.80,7.15) .. (6.15,8.40)
    -- (1.35,8.40) -- cycle;

  \begin{scope}
    \clip (1.35,8.65) rectangle (15.45,11.45);
    \foreach \f in {1.00,0.90,0.80,0.70,0.60,0.50,0.40,0.30,0.20,0.10} {
      \pgfmathsetmacro{\dx}{0.88*\f}
      \fill[white,fill opacity=0.12]
        (1.35,8.65) -- ({5.75+\dx},8.65)
        .. controls ({5.85+\dx},9.55) and ({5.25+\dx},10.55) .. ({4.75+\dx},11.45)
        -- (1.35,11.45) -- cycle;
      \fill[sepcore,fill opacity=0.055]
        (1.35,8.65) -- ({5.75+\dx},8.65)
        .. controls ({5.85+\dx},9.55) and ({5.25+\dx},10.55) .. ({4.75+\dx},11.45)
        -- (1.35,11.45) -- cycle;
    }
  \end{scope}

  \draw[sepink,densely dashed,line width=0.95pt] (1.35,8.65) -- (6.80,8.65);

  \draw[subgray!65,dotted,line width=0.85pt]
    (11.35,6.45) .. controls (11.15,7.90) and (10.75,9.75) .. (10.55,11.45);

  \fill[sepink] (3.10,9.24) circle (2.4pt);
  \draw[sepink!85,densely dotted,line width=0.7pt] (1.35,9.24) -- (3.10,9.24);
  \draw[sepink!85,densely dotted,line width=0.7pt] (3.10,6.45) -- (3.10,9.24);
  \node[anchor=west,font=\fontsize{6.1pt}{7.1pt}\selectfont,text=sepink,inner sep=1.8pt,
        fill=white,fill opacity=0.88,text opacity=1,rounded corners=1.2pt]
    at (3.24,9.24) {Fix \((s, r)\), then \(L \to \infty\)};

  \node[anchor=north west,font=\fontsize{6.8pt}{8.4pt}\selectfont,text=sepink,align=left,
        fill=white,fill opacity=0.84,text opacity=1,inner sep=2.5pt,rounded corners=1.5pt]
    at (1.58,11.24)
    {\textbf{Certified Separation Regime} (Thm.~\ref{thm:main}, \code{separation3D}, \code{one_body_bound})\\[-0.5pt]
     \(\abs{G_L(x,y)} \le C\ee^{-c\,\dist(x,y)}\),\quad \(\norm{G_L}/L^3 \to 0\)\\[-0.5pt]
     \(0 \le \Upsilon_{i,L} \le C\ee^{-c L}\),\quad \textbf{\(\liminf_{L\to\infty} P_{2,L} > 0\)}};

  \node[anchor=west,font=\fontsize{6.6pt}{8.2pt}\selectfont,text=mottink,align=left,
        fill=white,fill opacity=0.84,text opacity=1,inner sep=2.5pt,rounded corners=1.5pt]
    at (1.58,7.52)
    {\textbf{Certified Charge Decay} (Thm.~\ref{thm:charge}, \code{charge_decay})\\[-0.5pt]
     Every fixed \(s > 0\), \(0 < r \le r_0(s)\):\\[-0.5pt]
     \(\abs{G_L(x,y)} \le C\ee^{-c\,\dist(x,y)}\),\quad \(0 \le \Upsilon_{i,L} \le C\ee^{-c L}\)};

  \node[anchor=west,font=\fontsize{6.2pt}{7.4pt}\selectfont,text=subgray,align=left,
        fill=white,fill opacity=0.90,text opacity=1,inner sep=2pt,rounded corners=1.2pt]
    at (6.72,9.72)
    {Non-optimized envelope\\[-0.5pt]\(0 < r \le r_0(s)\)};
  \draw[subgray!80,->,line width=0.55pt] (6.68,9.72) -- (5.88,9.72);

  \node[font=\fontsize{6.5pt}{8.0pt}\selectfont,text=subgray,align=center,
        fill=white,fill opacity=0.90,text opacity=1,inner sep=2.5pt,rounded corners=1.5pt]
    at (12.95,9.05)
    {\textbf{Outside certified region}\\[-0.5pt]
     Exact phase boundaries\\[-0.5pt]
     \(U_c/t\) and \(s_c(r)\) unproved here};

  \node[anchor=south,font=\fontsize{6.0pt}{7.0pt}\selectfont\itshape,text=subgray,
        fill=white,fill opacity=0.88,text opacity=1,inner sep=1.5pt,rounded corners=1pt]
    at (10.95,6.62) {Schematic Mott--SF crossover};
\end{scope}

\draw[subgray!80,line width=0.65pt] (1.35,6.45) rectangle (15.45,11.45);
\draw[subgray!80,line width=0.6pt] (1.35,6.45) -- (1.35,6.33);
\node[below=1pt,font=\scriptsize] at (1.35,6.33) {\(0\)};
\draw[subgray!80,line width=0.6pt] (3.10,6.45) -- (3.10,6.33);
\node[below=1pt,font=\scriptsize,text=sepink] at (3.10,6.33) {\(r\)};
\draw[subgray!80,line width=0.6pt] (6.15,6.45) -- (6.15,6.33);
\node[below=1pt,font=\scriptsize,text=mottink] at (6.15,6.33) {\(r_0(s)\)};
\node[font=\footnotesize] at (8.40,5.66) {Hopping ratio \(r = t/U\) (schematic scale; strong coupling on the left)};

\draw[subgray!80,line width=0.6pt] (1.35,6.45) -- (1.23,6.45);
\node[left=1pt,font=\scriptsize] at (1.23,6.45) {\(0\)};
\draw[subgray!80,line width=0.6pt] (1.35,8.65) -- (1.23,8.65);
\node[left=1pt,font=\scriptsize,text=sepink] at (1.23,8.65) {\(s_0\)};
\draw[subgray!80,line width=0.6pt] (1.35,9.24) -- (1.23,9.24);
\node[left=1pt,font=\scriptsize,text=sepink] at (1.23,9.24) {\(s\)};
\node[rotate=90,font=\footnotesize] at (0.42,8.95) {Superexchange time \(s = 2\beta t^2/U\)};

\node[anchor=north west,font=\fontsize{7.4pt}{8.6pt}\selectfont\bfseries,text=chargeink,inner sep=0pt]
  at (0.10,5.28) {(b) Active-cell barrier for charge and winding};

\fill[chargefill!55] (0.10,1.38) rectangle (7.65,4.95);
\draw[chargeink!60,line width=0.65pt,rounded corners=2pt] (0.10,1.38) rectangle (7.65,4.95);

\begin{scope}[shift={(0.68,2.10)}]
  \draw[subgray!75,->,line width=0.55pt] (-0.18,0.0) -- (-0.18,2.20);
  \node[left=1pt,font=\fontsize{6.0pt}{7.0pt}\selectfont,text=subgray] at (-0.18,0.05) {\(0\)};
  \node[left=1pt,font=\fontsize{6.0pt}{7.0pt}\selectfont,text=subgray] at (-0.18,2.10) {\(\beta\)};
  \node[rotate=90,font=\fontsize{6.0pt}{7.0pt}\selectfont,text=subgray] at (-0.34,1.10) {\(\tau\)};

  \foreach \k/\sx in {0/0.40, 1/1.15, 2/1.90, 3/2.65, 4/3.40} {
    \draw[subgray!35,line width=0.7pt] (\sx,0.0) -- (\sx,2.05);
    \fill[subgray!65] (\sx,0.0) circle (1.6pt);
    \fill[subgray!65] (\sx,2.05) circle (1.6pt);
  }
  \fill[chargeink!20] (0.24,0.0) rectangle (0.56,0.52);
  \fill[chargeink!20] (0.99,0.34) rectangle (1.31,1.02);
  \fill[chargeink!20] (1.74,0.82) rectangle (2.06,1.50);
  \fill[chargeink!20] (2.49,1.30) rectangle (2.81,1.90);
  \fill[chargeink!20] (3.24,1.60) rectangle (3.56,2.05);

  \draw[chargeink,line width=1.4pt]
    (0.40,0.0) -- (0.40,0.40) -- (1.15,0.40) -- (1.15,0.90) -- (1.90,0.90)
    -- (1.90,1.40) -- (2.65,1.40) -- (2.65,1.78) -- (3.40,1.78) -- (3.40,2.05);
  \fill[chargeink] (0.40,0.0) circle (2.2pt);
  \fill[chargeink] (3.40,2.05) circle (2.2pt);
  \node[below=1.5pt,font=\fontsize{6.2pt}{7.0pt}\selectfont,text=chargeink] at (0.40,0.0) {\(x\)};
  \node[above=1.5pt,font=\fontsize{6.2pt}{7.0pt}\selectfont,text=chargeink] at (3.40,2.05) {\(y\)};

  \node[anchor=west,font=\fontsize{6.1pt}{7.6pt}\selectfont,text=subgray,align=left,text width=2.95cm]
    at (3.76,1.04)
    {\textbf{Open hop \(G_L(x,y)\):}\\[-0.5pt]
     \(\abs{A} \ge \dist(x,y)\)\\[2pt]
     \textbf{Winding \(W_i \ne 0\):}\\[-0.5pt]
     \(\abs{A} \ge L\) (spans all slices)\\[2pt]
     \textcolor{chargeink}{\textbf{Weight \(\le \ee^{-(w/32)\abs{A}}\)}}\\
     \(\Rightarrow \abs{G_L}\le C\ee^{-c\,\dist}\),\\
     \(\phantom{\Rightarrow\,}\Upsilon_{i,L}\le C\ee^{-cL}\).};
\end{scope}

\node[anchor=north west,font=\fontsize{7.4pt}{8.6pt}\selectfont\bfseries,text=sepink,inner sep=0pt]
  at (8.15,5.28) {(c) Neutral two-hop swaps drive macroscopic cycles};

\fill[sepfill!55] (8.15,1.38) rectangle (15.70,4.95);
\draw[sepink!60,line width=0.65pt,rounded corners=2pt] (8.15,1.38) rectangle (15.70,4.95);

\begin{scope}[shift={(8.45,2.10)}]
  \foreach \k/\sx in {0/0.30, 1/1.10, 2/1.90, 3/2.70} {
    \draw[subgray!30,line width=0.7pt] (\sx,0.0) -- (\sx,2.05);
  }
  \fill[coinfill] (0.14,0.42) rectangle (1.26,1.06);
  \draw[coinink!55,densely dashed,line width=0.55pt] (0.14,0.42) rectangle (1.26,1.06);
  \fill[coinfill] (0.94,1.26) rectangle (2.06,1.82);
  \draw[coinink!55,densely dashed,line width=0.55pt] (0.94,1.26) rectangle (2.06,1.82);
  \draw[sepink,line width=1.35pt]
    (0.30,0.0) -- (0.30,0.52) -- (1.04,0.52) -- (1.04,0.96) -- (1.10,0.96)
    -- (1.10,1.30) -- (1.84,1.30) -- (1.84,1.72) -- (1.90,1.72) -- (1.90,2.05);
  \draw[linknavy,line width=1.35pt]
    (1.10,0.0) -- (1.10,0.52) -- (1.16,0.52) -- (1.16,0.96) -- (0.30,0.96) -- (0.30,2.05);
  \draw[mottink,line width=1.35pt]
    (1.90,0.0) -- (1.90,1.30) -- (1.96,1.30) -- (1.96,1.72) -- (1.10,1.72) -- (1.10,2.05);
  \draw[subgray!65,line width=1.0pt] (2.70,0.0) -- (2.70,2.05);

  \fill[sepink] (0.30,0.0) circle (2.0pt);
  \fill[linknavy] (1.10,0.0) circle (2.0pt);
  \fill[mottink] (1.90,0.0) circle (2.0pt);
  \fill[linknavy] (0.30,2.05) circle (2.0pt);
  \fill[mottink] (1.10,2.05) circle (2.0pt);
  \fill[sepink] (1.90,2.05) circle (2.0pt);

  \node[below=1.5pt,font=\fontsize{6.0pt}{6.8pt}\selectfont,text=subgray] at (0.30,0.0) {\(a\)};
  \node[below=1.5pt,font=\fontsize{6.0pt}{6.8pt}\selectfont,text=subgray] at (1.10,0.0) {\(b\)};
  \node[below=1.5pt,font=\fontsize{6.0pt}{6.8pt}\selectfont,text=subgray] at (1.90,0.0) {\(c\)};
  \node[above=1.5pt,font=\fontsize{6.0pt}{6.8pt}\selectfont,text=subgray] at (0.30,2.05) {\(b\)};
  \node[above=1.5pt,font=\fontsize{6.0pt}{6.8pt}\selectfont,text=subgray] at (1.10,2.05) {\(c\)};
  \node[above=1.5pt,font=\fontsize{6.0pt}{6.8pt}\selectfont,text=subgray] at (1.90,2.05) {\(a\)};
  \node[font=\fontsize{5.6pt}{6.4pt}\selectfont,text=coinink] at (0.68,0.74) {\(n{=}2\)};

  \node[anchor=west,font=\fontsize{6.0pt}{7.4pt}\selectfont,text=subgray,align=left,text width=3.95cm]
    at (3.00,1.04)
    {\textbf{2-hop round trip (\(x\to y\to x\)):}\\[-0.5pt]
     Zero net charge shift; leading\\[-0.5pt]
     swap rate \(\sim 2t^2/U\) per bond.\\[2pt]
     \textbf{Fair return choice:}\\[-0.5pt]
     Either particle at \(y\) returns,\\[-0.5pt]
     swapping labels with prob.\ \(1/2\).\\[2pt]
     \textcolor{sepink}{\textbf{3D percolation (\(s\ge s_0\)):}}\\[-0.5pt]
     \(\liminf_{L\to\infty} P_{2,L} > 0\).};
\end{scope}

\draw[subgray!55,line width=0.55pt] (0.10,1.08) -- (15.70,1.08);
\draw[subgray!55,line width=0.55pt] (0.10,0.08) -- (15.70,0.08);

\foreach \f in {1.0,0.7,0.4} {
  \fill[sepcore,fill opacity=0.18] (0.15,{0.83-0.12*\f}) rectangle (0.55,{0.83+0.12*\f});
}
\draw[sepink,densely dashed,line width=0.8pt] (0.15,0.71) -- (0.55,0.71);
\node[anchor=west,font=\scriptsize,inner sep=0pt] at (0.68,0.83)
  {\textbf{\textcolor{sepink}{Separation regime}} (\(s\ge s_0,\, 0<r\le r_0(s)\)): Thm.~\ref{thm:main}};

\foreach \f in {1.0,0.7,0.4} {
  \fill[mottcore,fill opacity=0.14] (8.18,{0.83-0.12*\f}) rectangle (8.58,{0.83+0.12*\f});
}
\node[anchor=west,font=\scriptsize,inner sep=0pt] at (8.71,0.83)
  {\textbf{\textcolor{mottink}{Charge decay}} (all \(s>0,\, 0<r\le r_0(s)\)): Thm.~\ref{thm:charge}};

\draw[subgray!22,thin] (0.10,0.58) -- (15.70,0.58);

\begin{scope}
  \clip (0.15,0.22) rectangle (0.55,0.46);
  \fill[outfill!70] (0.15,0.22) rectangle (0.55,0.46);
  \foreach \k in {0.0,0.12,...,0.60} {
    \draw[subgray!28,line width=0.38pt] (\k,0.18) -- ++(0.32,0.32);
  }
\end{scope}
\draw[subgray!55,thin] (0.15,0.22) rectangle (0.55,0.46);
\node[anchor=west,font=\scriptsize,inner sep=0pt] at (0.68,0.34)
  {\textbf{Unproved exterior}: exact critical boundaries open};

\fill[coinfill] (8.18,0.22) rectangle (8.58,0.46);
\draw[coinink!60,densely dashed,line width=0.55pt] (8.18,0.22) rectangle (8.58,0.46);
\node[anchor=west,font=\scriptsize,inner sep=0pt] at (8.71,0.34)
  {\textbf{\textcolor{coinink}{Registered 2-hop cell}}: neutral label-swap switch};
\end{tikzpicture}
\caption{Main result and microscopic mechanism in the three-dimensional unit-filling canonical Bose--Hubbard model~\eqref{eq:intro-Hphys}.
\textbf{(a)} Certified regimes in the \((r, s)\) plane, where \(r = t/U\) and \(s = 2\beta t^2/U\) (equivalently \(\beta U = s/(2r^2)\)). Feathered edges indicate non-optimized existence envelopes rather than sharp phase boundaries: exponential decay of \(G_L(x,y)\) and \(\Upsilon_{i,L}\) holds at every fixed \(s > 0\) for all \(0 < r \le r_0(s)\) (Theorem~\ref{thm:charge}), while for \(s \ge s_0\) macroscopic permutation cycles \(\liminf_{L\to\infty} P_{2,L} > 0\) coexist with exponential charge decay and \(\norm{G_L}/L^3 \to 0\) in the same Gibbs state (Theorem~\ref{thm:main}).
\textbf{(b)} Open single-particle insertions and nonzero total winding \(W_i\) force spanning active spacetime chains and are exponentially suppressed.
\textbf{(c)} Virtual two-hop round trips (\(x \to y \to x\)) carry zero net charge displacement yet swap real-particle labels with fair-coin probability \(1/2\), percolating into macroscopic cycles in three dimensions for \(s \ge s_0\).}
\label{fig:overview}
\end{figure}

\subsection{Main theorems}\label{subsec:main-results}

Fix an integer side length \(L \ge 3\) and let \(\Lambda_L = (\Z/L\Z)^3\) have volume \(V = L^3\) and periodic \(\ell^1\) graph distance \(\dist(x,y)\). In the canonical sector with \(N = V\) bosons and no occupation cutoff, the microscopic Hamiltonian \(\Hphys\) in~\eqref{eq:intro-Hphys} acts on the full occupation Hilbert space \(\ell^2(\cO_L)\) of dimension \(\binom{2V-1}{V}\), with partition function \(Z_L = \Tr\,\ee^{-\beta\Hphys}\) and one-body density matrix
\begin{equation}\label{eq:intro-G}
  G_L(x,y) = \langle b_x^\dagger b_y\rangle = \frac{1}{Z_L}\Tr\bigl(\ee^{-\beta\Hphys} b_x^\dagger b_y\bigr),
  \qquad x,y \in \Lambda_L.
\end{equation}
For each coordinate axis \(i \in \{1,2,3\}\) and total twist angle \(\varphi \in \R\), let \(\Hphys^{(i)}(\varphi)\) multiply each directed nearest-neighbor hop along axis \(i\) by the uniform Peierls phase \(\ee^{\ii(\varphi/L)\,\mathrm{step}_i(e)}\), with twisted partition function \(Z_{i,L}(\varphi) = \Tr\,\ee^{-\beta\Hphys^{(i)}(\varphi)}\), total free energy \(F_{i,L}(\varphi) = -\beta^{-1}\log Z_{i,L}(\varphi)\), and equilibrium superfluid stiffness (helicity modulus)~\cite{Fisher1973,Rousseau2014}
\begin{equation}\label{eq:intro-stiff}
  \Upsilon_{i,L} = \frac{L^2}{V} F_{i,L}''(0) = \frac{L^2}{\beta V}\E\bigl[W_i^2\bigr],
\end{equation}
where \(W_i \in \Z\) is the total signed winding summed over all \(V\) particles across a torus cut perpendicular to axis \(i\) (Theorem~\ref{thm:response}).

To track real-particle permutations in the same canonical Gibbs state, let \(\Hlab\) be the corresponding Hamiltonian acting on the labelled configuration space \(\Lambda_L^V\), so that symmetrization recovers \(\Hphys\) and the bosonic hopping matrix elements exactly (Proposition~\ref{prop:basis}). Closing the labelled thermal kernel by a permutation \(\sigma \in S_V\) defines the strictly positive probability distribution
\begin{equation}\label{eq:intro-prob}
  p_L(\sigma) = \frac{1}{V!\, Z_L} \sum_{X \in \Lambda_L^V} \bigl(\ee^{-\beta\Hlab}\bigr)_{X,\,X\circ\sigma},
  \qquad \sum_{\sigma\in S_V} p_L(\sigma) = 1.
\end{equation}
Denoting by \(\cC\) the distinct cycles of \(\sigma\) (including fixed points), the probability that two distinct particles chosen uniformly without replacement lie in the same cycle is
\begin{equation}\label{eq:intro-P2}
  P_{2,L} = \E\bigl[\mathrm{pair}(\sigma)\bigr],
  \qquad
  \mathrm{pair}(\sigma) = \frac{\sum_{\cC}\abs{\cC}(\abs{\cC}-1)}{V(V-1)}.
\end{equation}
Sampling with replacement, as in the loop statistic of Barp et al.~\cite[Eq.~(3.1)]{Barp2015}, gives \(\E\sum_{\cC}(\abs{\cC}/V)^2 = V^{-1}+(1-V^{-1})P_{2,L}\).
For any distribution on \(S_V\), the mean cycle length seen by a uniformly tagged particle obeys \(\E[\mathrm{tag}(\sigma)] = 1 + (V-1) P_{2,L}\), so \(\liminf_{L\to\infty} P_{2,L} > 0\) implies directly that a uniformly positive fraction of particles belong to volume-proportional cycles in expectation (mean tagged cycle length \(\Omega(L^3)\)), a strictly stronger property than merely having divergent cycle lengths.

\begin{theorem}[Macroscopic cycles with exponentially small correlations and stiffness]\label{thm:main}
Consider the three-dimensional canonical Bose--Hubbard model~\eqref{eq:intro-Hphys} at unit filling \(N = V = L^3\) with arbitrary repulsion \(U > 0\). There exists a finite threshold \(s_0 > 0\) such that for every fixed real number \(s \ge s_0\), there exists \(r_0(s) > 0\) such that for every fixed real number \(0 < r \le r_0(s)\), setting \(t = U r\) and \(\beta = s / (2 U r^2)\):
\begin{enumerate}
  \item There exist volume-independent constants \(C, c > 0\) such that for every integer \(L \ge 3\), every \(x, y \in \Lambda_L\), and every coordinate axis \(i \in \{1,2,3\}\),
  \begin{equation}\label{eq:main-charge}
    \abs{G_L(x,y)} \le C \ee^{-c\,\dist(x,y)},
    \qquad
    0 \le \Upsilon_{i,L} = \frac{L^2}{V} F_{i,L}''(0) = \frac{L^2}{\beta V}\E\bigl[W_i^2\bigr] \le C \ee^{-c L},
  \end{equation}
  where \(F_{i,L}(\varphi)\) is twice differentiable at \(\varphi = 0\) with \(F_{i,L}'(0) = 0\).
  \item Viewing \(G_L = (G_L(x,y))_{x,y\in\Lambda_L}\) as a bounded linear operator on complex \(\ell^2(\Lambda_L)\), there exists \(B_0 > 0\) independent of \(L\) such that \(\norm{G_L} \le B_0\) for all \(L \ge 3\), and consequently
  \begin{equation}\label{eq:main-no-bec}
    \lim_{L\to\infty} \frac{\norm{G_L}}{L^3} = 0.
  \end{equation}
  \item Along all integer side lengths \(L \to \infty\) at the exact same fixed parameters \((s, r, \beta)\),
  \begin{equation}\label{eq:main-cycles}
    \liminf_{L\to\infty} P_{2,L} > 0.
  \end{equation}
\end{enumerate}
\end{theorem}

The exponential suppression of charge correlations and equilibrium stiffness does not require \(s\) to be large; it holds individually at every positive superexchange time.

\begin{theorem}[Uniform exponential charge decay at every fixed \(s > 0\)]\label{thm:charge}
For every fixed real number \(s > 0\), there exists \(r_0(s) > 0\) such that for every fixed \(0 < r \le r_0(s)\) and arbitrary \(U > 0\) with \(t = U r\) and \(\beta = s/(2 U r^2)\), conclusions~\textup{(1)} and~\textup{(2)} of Theorem~\ref{thm:main} hold with volume-independent constants \(C, c, B_0 > 0\) for all integers \(L \ge 3\).
\end{theorem}

\begin{remark}[Order of quantifiers and scaling with \(U\)]\label{rem:units}
In Theorem~\ref{thm:main}, the quantifiers are strictly ordered: first \(s_0 > 0\) is fixed; then for each fixed \(s \ge s_0\) a threshold \(r_0(s) > 0\) is chosen; then for each fixed \(0 < r \le r_0(s)\) and \(U > 0\) the physical parameters \((t, U, \beta)\) are held fixed while the thermodynamic limit \(L \to \infty\) is taken along \emph{all} integers \(L \ge 3\) (with no subsequence selection and no scaling of \(t\), \(U\), or \(\beta\) with \(L\)). Because \(\Hphys = U H\) and \(\beta \Hphys = B H\) with dimensionless inverse temperature \(B = \beta U = s/(2 r^2)\), the thermal operator \(\ee^{-\beta\Hphys}\), the partition function \(Z_L\), the one-body matrix \(G_L\), the permutation law \(p_L(\sigma)\), and the total winding distribution depend only on \((L, r, B)\), while \(F_{i,L}\) and \(\Upsilon_{i,L}\) scale linearly with \(U\). Setting \(U = 1\) (the convention used in the Lean formalization) and replacing \(C\) by \(\max(1,U)C\) recovers arbitrary \(U > 0\) immediately without altering \(s_0\) or \(r_0(s)\); this conversion is checked directly in \code{scripts/Units.lean}.
\end{remark}

\subsection{Relation to earlier work}\label{subsec:background}

Several rigorous and numerical works have examined the relation between long cycles and condensation across bosonic models. For bosons with infinite-range hopping, Boland and Pul\'e~\cite{BolandPule2008} proved that the long-cycle density in the canonical hard-core model is positive precisely when the condensate density is positive (though the two densities can differ), and for finite on-site repulsion in the same geometry Boland~\cite{Boland2009} proved that the long-cycle density vanishes without BEC in the grand-canonical ensemble. Both results count particles in cycles longer than a fixed cutoff after taking the thermodynamic limit; with nearest-neighbor hopping, our bound on \(P_{2,L}\) assigns positive weight to cycles of order \(V\) even when the condensate density vanishes.

In other settings, Betz and Ueltschi~\cite{Betz2009} proved the emergence of macroscopic cycles above a critical density for spatial random permutations with suitable one-body jump weights, while Shpani et al.~\cite{Shpani2020} used quantum Monte Carlo simulations in two-dimensional hard-core lattice Bose models to distinguish insulating phases by their cycle-length distributions. For one- and two-dimensional continuum gases, S\"ut\H{o}~\cite{Suto2024} argued that long-range attraction could produce infinite cycles without BEC; by contrast, the interaction in~\eqref{eq:intro-Hphys} is purely repulsive and local.

Optical-lattice realizations of the Bose--Hubbard model~\cite{Jaksch1998,Greiner2002} provide a physical setting for the virtual two-hop processes above: in two-component Mott insulators such hops generate effective spin superexchange at second order~\cite{Kuklov2003,Duan2003}, and the resulting spin dynamics were observed by Trotzky et al.~\cite{Trotzky2008} in optical double wells. In our single-component model, the labels in~\eqref{eq:intro-prob} carry no internal spin degree of freedom and simply track the paths of identical bosons through the trace.

On the charge-localization side, Aizenman et al.~\cite{Aizenman2004} proved exponential decay of the one-body density matrix for half-filled hard-core bosons in a sufficiently strong staggered potential, and for a Bose--Hubbard model restricted to \(n_x \le 2\), Fern\'andez, Fr\"ohlich and Ueltschi~\cite[Theorem~1.2]{Fernandez2006} proved that the grand-canonical density approaches one exponentially in \(\beta\) inside a strong-coupling Mott region. Theorem~\ref{thm:charge} works at exact canonical filling \(N = V\) without a local occupation cutoff, bounding both the one-body correlations and the twist response.

Methodologically, our cycle argument draws on the loop representations of quantum spins~\cite{Toth1993,Ueltschi2013} and the induction over pinned trajectories developed for the three-dimensional quantum Heisenberg ferromagnet~\cite{OpenAI2026}. For unweighted random interchange, infinite cycles at large fixed times were proved on \(\Z^d\) for \(d \ge 5\) by Elboim and Sly~\cite{Elboim2024}, and an infinite-volume argument for \(d \ge 3\) is given in the SauersML preprint~\cite{SauersML2026}. On periodic tori at large fixed times, a uniform positive lower bound on the probability that two independent uniform sites share a cycle holds in dimensions three and four~\cite[Theorem~1.1]{Misaki34D}, whereas on two-dimensional square tori this probability vanishes at every fixed time~\cite{Misaki2D}.

In the Bose--Hubbard model, fluctuating site occupations correlate the exchange events, so the torus theorem for independent Poisson clocks does not apply directly; the proof must overcome three further difficulties:
\begin{enumerate}
  \item \emph{No occupation cutoff and coupled charge fluctuations.} Bosonic occupations are unbounded, and the canonical constraint \(N = V\) couples all spatial regions globally. We control both simultaneously using a discrete-time routing-film representation, uniform spacetime activity bounds across all particle-number sectors, and a stationary-vacancy canonical projection theorem (Section~\ref{sec:charge}).
  \item \emph{Non-independent physical wiring and repeated turns.} Isolated two-hop exchanges are embedded inside a fluctuating correlated film alongside residual higher-order events. We register isolated round trips and attach fair coins to the microscopic within-site wiring without altering the exact conditional permutation law, keeping a single coin realization fixed across all iterates of the permutation (Section~\ref{sec:wiring}).
  \item \emph{Input-dependent switch exits and correlated local swaps.} In the resulting switch circuit with feedback, distinct pins require distinct exit predicates, where the first-power exit inequality fails; we establish a general fourth-power simultaneous exit inequality (Theorem~\ref{thm:joint-exits}) and pair it with commuting local path-insertion operators whose exact cross-covariances avoid independence assumptions across macroboxes (Sections~\ref{sec:switches}--\ref{sec:macroscopic}).
\end{enumerate}

\subsection{Organization}\label{subsec:org}

The paper is organized to mirror the logical architecture of the formal proof while remaining completely self-contained. Section~\ref{sec:model} constructs the full canonical occupation basis, the labelled permutation distribution, the nonnegative path-integral and twist-curvature formulas, and the fixed-volume continuous-time limit of discrete-time routing films. Section~\ref{sec:charge} develops the spacetime activity bounds and canonical projection estimates and proves Theorem~\ref{thm:charge}. Section~\ref{sec:wiring} isolates rare two-hop round trips and couples them to a fair-coin switch circuit without resampling. Section~\ref{sec:switches} proves the fourth-power exit inequality, conditioned one-point flux dissipation, and the multiscale three-dimensional spatial energy and pin-avoidance induction. Section~\ref{sec:macroscopic} performs the two-cutoff local swap comparisons and stratified reservoir extraction to obtain a volume-independent lower bound on \(P_{2,L}\). Section~\ref{sec:assembly} fixes the unified parameter schedule and completes the proof of Theorem~\ref{thm:main}. Section~\ref{sec:discussion} discusses physical implications and open problems. The standalone Lean~4.36.0 formalization \code{mott-cycles-3d-lean} is publicly available on GitHub (\url{https://github.com/takkyu2/mott-cycles-3d-lean}) and archived on Zenodo (\url{https://doi.org/10.5281/zenodo.25577104}); Appendix~\ref{app:verification} documents the declaration concordance and local dual-kernel verification record.

To keep the scope sharp, we state explicitly what is \emph{not} proved here: the label ``Mott'' refers to the strong-coupling unit-filling regime with exponentially decaying \(G_L\) and \(\Upsilon_{i,L}\), without proving a zero-temperature spectral gap; we do not determine sharp critical curves or optimal constants \((s_0, r_0)\), existence of \(\lim_{L\to\infty} P_{2,L}\), individual cycle-winding decompositions, Poisson--Dirichlet ranked cycle laws, positive-temperature compressibility, or optical Drude weights. No external theorem or numerical estimate is assumed anywhere in the proofs.

\section{Model and Path Representations}\label{sec:model}

Throughout Sections~\ref{sec:model}--\ref{sec:assembly}, we set the energy unit to \(U = 1\), so that \(r = t/U \ge 0\) is the dimensionless hopping amplitude and \(B = \beta U > 0\) is the dimensionless inverse temperature (with \(B = s/(2 r^2)\) when parametrized by \(s = 2\beta t^2/U\)). The linear rescaling to arbitrary physical repulsion \(U > 0\) is verified in Section~\ref{sec:assembly}.

\subsection{Canonical basis and permutation law}\label{subsec:basis}

Let \(S\) be a finite set of lattice sites and \(N \in \Nat\) a canonical particle number. The full canonical occupation space with no local cap is
\[
  \cO(S, N) := \Bigl\{ u : S \to \Nat \;\Big|\; \sum_{a\in S} u_a = N \Bigr\},
\]
and the labelled configuration space is \(\mathcal{X}(S, N) := \{1,\dots,N\} \to S\). Each labelled configuration \(X \in \mathcal{X}(S,N)\) determines an occupation \(u(X) \in \cO(S,N)\) via \(u(X)_a = \abs{\{k : X_k = a\}}\). Write \(\mathcal{L}(u) = \{X \in \mathcal{X}(S,N) : u(X) = u\}\) for the fiber over \(u\), and define the \emph{seam factorial}
\begin{equation}\label{eq:seam-factor}
  \seam(u) := \prod_{a\in S} u_a!.
\end{equation}
For \(X, Y \in \mathcal{X}(S,N)\), a \emph{seam} is a permutation \(\sigma \in S_N\) satisfying \(X \circ \sigma = Y\). On the occupation basis \(\R^{\cO(S,N)}\), the bosonic hopping operator \(b_b^\dagger b_a\) is represented by the matrix \(B_{a,b}\) with entry
\[
  (B_{a,b})_{u,v} = \sqrt{u_a v_b}
  \qquad\text{if } v = u - \delta_a + \delta_b,
\]
and \(0\) otherwise (row index \(u\) denotes the initial occupation and column index \(v\) the final occupation; in particular \(B_{y,x}\) represents \(b_x^\dagger b_y\)). On the labelled space \(\R^{\mathcal{X}(S,N)}\), the corresponding single-particle hop operator \(M_{a,b}\) has entry
\[
  (M_{a,b})_{X,Y} = \sum_{k=1}^N \ind{X_k = a \text{ and } X[k \mapsto b] = Y},
\]
where \(X[k \mapsto b]\) updates the position of particle \(k\) to \(b\). Define the column-normalized symmetric inclusion \(J : \R^{\cO(S,N)} \to \R^{\mathcal{X}(S,N)}\) by \(J_{X,u} = \abs{\mathcal{L}(u)}^{-1/2}\ind{u(X)=u}\), and for any matrix \(K\) on \(\mathcal{X}(S,N)\) and \(\sigma \in S_N\), write the \(\sigma\)-closed trace as
\begin{equation}\label{eq:inserted-trace}
  \Tr_\sigma(K) := \sum_{X\in\mathcal{X}(S,N)} K_{X,\,X\circ\sigma}.
\end{equation}

\begin{proposition}[Occupation--label intertwining; \code{Mott.particle_basis}]\label{prop:basis}
For every finite set \(S\) and \(N \in \Nat\):
\begin{enumerate}
  \item The occupation map \(X \mapsto u(X)\) is surjective onto \(\cO(S,N)\), with \(\abs{\mathcal{L}(u)}\,\seam(u) = N!\) for every \(u \in \cO(S,N)\).
  \item The number of seams \(\sigma \in S_N\) with \(X \circ \sigma = Y\) equals \(\seam(u(X))\) if \(u(X) = u(Y)\) and \(0\) otherwise.
  \item The inclusion \(J\) has orthonormal columns (\(J^{\mathsf T} J = \Id\)), intertwines hopping (\(M_{a,b} J = J B_{a,b}\) for all \(a,b \in S\)), satisfies \(B_{a,a} = \operatorname{diag}(u \mapsto u_a)\), and obeys \((N!)^{-1}\sum_{\sigma\in S_N}\Tr_\sigma(\Id) = \abs{\cO(S,N)}\).
\end{enumerate}
\end{proposition}

\begin{proof}
Surjectivity follows by partitioning \(\{1,\dots,N\}\) into consecutive blocks of lengths \(u_a\). The symmetric group \(S_N\) acts transitively on \(\mathcal{L}(u)\) by right composition, and the stabilizer of any \(X \in \mathcal{L}(u)\) is the direct product of site permutations \(\prod_a S_{u_a}\) of order \(\seam(u)\), yielding both \(\abs{\mathcal{L}(u)}\,\seam(u) = N!\) and the seam count. Orthonormality \(J^{\mathsf T} J = \Id\) holds because distinct fibers \(\mathcal{L}(u)\) are disjoint. For the intertwining identity, fix \(X \in \mathcal{L}(u)\) and \(v = u - \delta_a + \delta_b\); for \(a \ne b\), exactly \(u_a\) particles in \(X\) reside at \(a\) and can hop to \(b\) in a single step, each landing in \(\mathcal{L}(v)\), while \(\abs{\mathcal{L}(u)} u_a = \abs{\mathcal{L}(v)} v_b\), so
\[
  (M_{a,b} J)_{X,v} = \frac{u_a}{\sqrt{\abs{\mathcal{L}(v)}}}
  = \frac{\sqrt{u_a v_b}}{\sqrt{\abs{\mathcal{L}(u)}}}
  = (J B_{a,b})_{X,v},
\]
and the diagonal case \(a = b\) gives \(u_a / \sqrt{\abs{\mathcal{L}(u)}}\). Finally, \(\sum_{\sigma} \Tr_\sigma(\Id) = \sum_u \abs{\mathcal{L}(u)}\seam(u) = N!\abs{\cO(S,N)}\).
\end{proof}

Now specialize to the three-dimensional cubic torus \(\Lambda_L = (\Z/L\Z)^3\) with \(L \ge 3\), volume \(V = L^3\), and canonical particle number \(N = V\). Let \(E_L = \Lambda_L \times \{1,2,3\} \times \{\pm 1\}\) be the set of directed nearest-neighbor bonds; for \(L \ge 3\), forward and backward steps along each axis reach distinct neighbors, so \(\abs{E_L} = 6 L^3\) and \(\dist(x,y) = 1\) holds if and only if there is a unique \(e \in E_L\) from \(\mathrm{src}(e) = x\) to \(\mathrm{dst}(e) = y\). Writing the dimensionless on-site potential as
\[
  U_{\mathrm{pot}}(u) := \sum_{x\in\Lambda_L} \frac{u_x(u_x - 1)}{2},
\]
the occupation-basis and labelled-basis Hamiltonians are
\begin{equation}\label{eq:model-H}
  H = \operatorname{diag}(U_{\mathrm{pot}}) - r \sum_{e\in E_L} B_{\mathrm{src}(e),\,\mathrm{dst}(e)},
  \qquad
  \Hlab = \operatorname{diag}\bigl(X \mapsto U_{\mathrm{pot}}(u(X))\bigr) - r \sum_{e\in E_L} M_{\mathrm{src}(e),\,\mathrm{dst}(e)}.
\end{equation}
Since \(J\) intertwines \(M_{a,b}\) with \(B_{a,b}\) and commutes with every function of the occupation \(u(X)\), we have \(\Hlab J = J H\) and hence \(\ee^{-B\Hlab} J = J \ee^{-B H}\). Because the symmetric projector \(P_{\mathrm{sym}} = J J^{\mathsf T}\) acts on \(\mathcal{X}(\Lambda_L, V)\) as \((V!)^{-1}\sum_{\sigma\in S_V} R_\sigma\) (where \((R_\sigma)_{X,Y} = \ind{Y = X\circ\sigma}\)), tracing over the occupation space yields the symmetrized labelled trace identity
\begin{equation}\label{eq:sym-trace}
  Z_L := \Tr(\ee^{-B H}) = \frac{1}{V!}\sum_{\sigma\in S_V} \Tr_\sigma\bigl(\ee^{-B\Hlab}\bigr),
\end{equation}
and the permutation law \(p_L(\sigma) := (V!\, Z_L)^{-1}\Tr_\sigma(\ee^{-B\Hlab})\) together with the one-body correlation \(G_L(x,y) := Z_L^{-1}\Tr(\ee^{-B H} B_{y,x})\).

For any \(\sigma \in S_N\) (\(N \ge 2\)), let \(\mathrm{orb}(\sigma,k) = \{\ell : \sigma\text{ maps }k\text{ to }\ell\text{ in some iterate}\}\) be the cycle of particle \(k\) (including fixed points), and define the three cycle observables
\begin{align}\label{eq:cycle-obs}
  \mathrm{tag}(\sigma) &:= \frac{1}{N}\sum_{k=1}^N \abs{\mathrm{orb}(\sigma,k)},
  \qquad
  \lmax(\sigma) := \frac{1}{N}\max_{1\le k\le N}\abs{\mathrm{orb}(\sigma,k)}, \notag\\
  \mathrm{pair}(\sigma) &:= \frac{1}{N(N-1)}\sum_{k=1}^N \bigl(\abs{\mathrm{orb}(\sigma,k)} - 1\bigr).
\end{align}

\begin{proposition}[Cycle statistics and canonical ensemble]\label{prop:ensemble}
In Lean (\code{tag_pair}, \code{largest_pair}, \code{canonical_ensemble}):
\begin{enumerate}
  \item For every integer \(N \ge 2\) and every probability distribution \(p\) on \(S_N\),
  \begin{equation}\label{eq:counting-ids}
    \E_p[\mathrm{tag}] = 1 + (N-1)\,\E_p[\mathrm{pair}],
    \qquad
    \bigl(\E_p[\lmax]\bigr)^2 \le \E_p[\mathrm{pair}] + \frac{1}{N}.
  \end{equation}
  \item For all \(L \ge 3\), \(r \ge 0\), and \(B \ge 0\): every site \(x\) admits a state \(u \in \cO(\Lambda_L,V)\) with \(u_x = V\); \(Z_L > 0\); \(p_L(\sigma) > 0\) for every \(\sigma \in S_V\) with \(\sum_\sigma p_L(\sigma) = 1\); \(\mathrm{pair}(\sigma) = \sum_{\cC}\abs{\cC}(\abs{\cC}-1)/(V(V-1))\); \(P_{2,L} = \E_{p_L}[\mathrm{pair}] \in [0,1]\);
  \[
    G_L(x,y) = \frac{1}{V!\,Z_L}\sum_{\sigma\in S_V}\Tr_\sigma\bigl(\ee^{-B\Hlab} M_{y,x}\bigr);
  \]
  and both identities in~\eqref{eq:counting-ids} hold for \(p = p_L\) with \(N = V = L^3\).
\end{enumerate}
\end{proposition}

\begin{proof}
In~\eqref{eq:counting-ids}, writing \(\abs{\mathrm{orb}(\sigma,k)} = (\abs{\mathrm{orb}(\sigma,k)} - 1) + 1\) and averaging over \(k\) gives \(\mathrm{tag}(\sigma) = 1 + (N-1)\mathrm{pair}(\sigma)\) pointwise. For the second inequality, choose \(k_*\) attaining \(\max_k \abs{\mathrm{orb}(\sigma,k)}\); summing \(\abs{\mathrm{orb}(\sigma,\ell)} = \abs{\mathrm{orb}(\sigma,k_*)}\) over \(\ell \in \mathrm{orb}(\sigma,k_*)\) yields \(\abs{\mathrm{orb}(\sigma,k_*)}^2 \le \sum_{\ell=1}^N \abs{\mathrm{orb}(\sigma,\ell)} = N\,\mathrm{tag}(\sigma)\), hence
\[
  \lmax(\sigma)^2 \le \frac{\mathrm{tag}(\sigma)}{N} = \frac{N-1}{N}\mathrm{pair}(\sigma) + \frac{1}{N} \le \mathrm{pair}(\sigma) + \frac{1}{N}.
\]
Applying Cauchy--Schwarz \((\E_p[\lmax])^2 \le \E_p[\lmax^2]\) yields~\eqref{eq:counting-ids}.

In part~(2), placing all \(V\) particles on a single site \(x\) produces a valid configuration \(X\) fixed by every \(\sigma \in S_V\); because \(\lambda\Id - B\Hlab\) is entrywise nonnegative (with \(\lambda = B V^2\)), the identity term in its exponential series already gives \((\ee^{\lambda\Id - B\Hlab})_{X,X} \ge 1\), hence \((\ee^{-B\Hlab})_{X,X} \ge \ee^{-\lambda} > 0\) for all \(X\) (including at \(B = 0\)). This immediately yields \(p_L(\sigma) > 0\) for every \(\sigma \in S_V\) and \(Z_L > 0\). Grouping the sum in \(\mathrm{pair}(\sigma)\) by distinct orbits \(\cC\) gives \(\sum_{\cC}\abs{\cC}(\abs{\cC}-1)/(V(V-1))\), and inserting \(M_{y,x} J = J B_{y,x}\) into~\eqref{eq:sym-trace} gives the labelled trace formula for \(G_L(x,y)\).
\end{proof}

Notice that even at zero hopping (\(r = 0\)), particles sharing a multiply occupied site can be permuted at the time cut, so \(p_L\) is not supported solely on the identity permutation; exact rational enumeration on the \(27\)-particle cube \(L = 3\), \(N = V = 27\) at \(B = 0\) gives \(Z_3(0) = \binom{53}{26} = 973{,}469{,}712{,}824{,}056\) and \(P_{2,3}(0) = 1/28\) (checked in \code{scripts/finite_checks.py}).

\subsection{Path expansion and twist curvature}\label{subsec:paths-twist}

Set the diagonal shift \(\lambda := B V^2\). For every \(X \in \mathcal{X}(\Lambda_L, V)\), \(U_{\mathrm{pot}}(u(X)) \le V^2\), so \(\mathrm{stay}(X) := \lambda - B U_{\mathrm{pot}}(u(X)) \ge 0\). Define a finite event \(e \in \mathrm{Event}_L := \{\mathrm{stay}\} \sqcup (E_L \times \{1,\dots,V\})\): a stay event leaves \(X\) unchanged with rate \(\mathrm{stay}(X)\), while a hop event \((b, k)\) moves particle \(k\) along directed bond \(b\) with rate \(B r\) whenever \(X_k = \mathrm{src}(b)\) and \(0\) otherwise. A word \(w = (e_1,\dots,e_n)\) of length \(n\) advances \(X\) sequentially to a final configuration \(\mathrm{fin}(X,w)\) with nonnegative weight \(W_{\mathrm{word}}(X,w)\) equal to the product of the \(n\) transition rates along the trajectory.

For each history \(h = (\sigma, X, w) \in S_V \times \mathcal{X}(\Lambda_L, V) \times \mathrm{Event}_L^n\), define the closed path probability mass and the open one-body insertion mass
\begin{align}
  \mathrm{mass}(h) &:= \frac{\ee^{-\lambda}}{V!\, Z_L}\,\frac{1}{n!}\,W_{\mathrm{word}}(X,w)\,\ind{\mathrm{fin}(X,w) = X\circ\sigma},
  \label{eq:mass}\\
  \mathrm{openMass}_{a,b}(h) &:= \frac{\ee^{-\lambda}}{V!\, Z_L}\,\frac{1}{n!}\,W_{\mathrm{word}}(X,w)\,(M_{b,a})_{\mathrm{fin}(X,w),\,X\circ\sigma}.
  \label{eq:open-mass}
\end{align}
Expanding \(\ee^{-B\Hlab} = \ee^{-\lambda}\sum_{n=0}^\infty \frac{1}{n!}(\lambda\Id - B\Hlab)^n\) yields a common history space carrying closed and open nonnegative weights covering both \(p_L(\sigma)\) and \(G_L(x,y)\).

\begin{proposition}[Common nonnegative path expansion; \code{Mott.joint_histories}]\label{prop:histories}
For all \(L \ge 1\), \(r \ge 0\), and \(B \ge 0\): \(\mathrm{mass}(h) \ge 0\) for all \(n, h\); \(\sum_{n=0}^\infty \sum_h \mathrm{mass}(h) = 1\); summing \(\mathrm{mass}(\sigma,X,w)\) over \((n,X,w)\) recovers \(p_L(\sigma)\); summing \(\mathrm{openMass}_{a,b}(h)\) over \((n,h)\) recovers \(G_L(a,b) \ge 0\); every history with \(\mathrm{openMass}_{a,b}(h) > 0\) has hop count \(\hops(w) \ge \dist(a,b)\); \(\sum_{a\in\Lambda_L} G_L(a,a) = V\); and at \(r = 0\), \(\Tr_\sigma(\ee^{-B\Hlab}) = \sum_X \ind{X = X\circ\sigma}\,\ee^{-B U_{\mathrm{pot}}(u(X))}\).
\end{proposition}

\begin{proof}
Expanding the matrix exponential term by term gives \(\sum_w W_{\mathrm{word}}(X,w)\ind{\mathrm{fin}(X,w)=Y} = ((\lambda\Id - B\Hlab)^n)_{X,Y}\), whence dividing by \(n!\,V!\,Z_L\) and multiplying by \(\ee^{-\lambda}\) recovers both \(p_L(\sigma)\) and \(G_L(a,b)\). Nonnegativity of every term follows from \(r \ge 0\) and \(\mathrm{stay}(X) \ge 0\). If \(\mathrm{openMass}_{a,b}(h) > 0\), then \(u(\mathrm{fin}(X,w))\) and \(u(X)\) differ by moving one particle from \(b\) to \(a\), whereas each hop in \(w\) changes the \(\ell^1\) Wasserstein transport along the torus by at most \(1\), forcing \(\hops(w) \ge \dist(a,b)\). Summing \(G_L(a,a)\) over \(a\) inserts \(\sum_a B_{a,a} = V\Id\) into the canonical trace, giving \(V\). At \(r=0\), \(\Hlab\) is diagonal in the labelled basis, yielding the seam formula immediately.
\end{proof}

To couple the same path measure to equilibrium superfluid stiffness, let \(\mathrm{step}_i(e) \in \{-1,0,+1\}\) be the signed displacement of directed bond \(e\) along axis \(i \in \{1,2,3\}\), and let \(\mathrm{across}_i(e) \in \{-1,0,+1\}\) record signed crossings of the seam between coordinate \(L-1\) and \(0\) along axis \(i\). For a word \(w\), define the total signed displacement \(D_i(w) := \sum_j \mathrm{step}_i(e_j)\) and total signed winding \(W_i(w) := \sum_j \mathrm{across}_i(e_j)\) (where stay events contribute \(0\)). For \(\varphi \in \R\), define the twisted occupation Hamiltonian
\begin{equation}\label{eq:twisted-H}
  H_i(\varphi) := \operatorname{diag}(U_{\mathrm{pot}}) - r \sum_{e\in E_L} \ee^{\ii(\varphi/L)\,\mathrm{step}_i(e)} B_{\mathrm{src}(e),\,\mathrm{dst}(e)},
\end{equation}
with twisted partition function \(Z_{i,L}(\varphi) := \Tr(\ee^{-B H_i(\varphi)})\), free energy
\[
  F_{i,L}(\varphi) := -B^{-1}\log(\operatorname{Re} Z_{i,L}(\varphi)),
  \qquad
  W_{2,i} := \sum_{n=0}^\infty \sum_h \mathrm{mass}(h)\, W_i(w)^2,
\]
and dimensionless stiffness \(\Upsilon_{i,L}/U = L^2 W_{2,i}/(B V)\).

\begin{theorem}[Integer winding and twist curvature; \code{Mott.equilibrium_response}]\label{thm:response}
For every \(L \ge 3\), \(r \ge 0\), \(B > 0\), and axis \(i \in \{1,2,3\}\):
\begin{enumerate}
  \item Every closed history \(h = (\sigma, X, w)\) with \(\mathrm{mass}(h) > 0\) obeys \(D_i(w) = L\, W_i(w)\) and \(L\,\abs{W_i(w)} \le \hops(w)\).
  \item For every \(\varphi \in \R\), \(H_i(\varphi)\) is Hermitian, \(Z_{i,L}(\varphi)\) is real and strictly positive, and
  \[
    \frac{Z_{i,L}(\varphi)}{Z_L} = \sum_{n=0}^\infty \sum_{h} \mathrm{mass}(h)\,\ee^{\ii \varphi W_i(w)}.
  \]
  \item The series \(W_{2,i} = \E[W_i^2]\) converges, \(F_{i,L}\) is twice differentiable at \(\varphi = 0\) with \(F_{i,L}'(0) = 0\) and \(F_{i,L}''(0) = W_{2,i}/B\), and
  \[
    0 \le \frac{L^2}{B V}\E\bigl[W_i^2\bigr] = \frac{L^2}{V} F_{i,L}''(0).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
Lift each coordinate \(x_i \in \{0,\dots,L-1\}\) to \(\Z\); a directed bond \(e\) changes \(x_i\) by \(\mathrm{step}_i(e) - L\,\mathrm{across}_i(e)\). Summing over all particles along a closed history (\(\mathrm{fin}(X,w) = X \circ \sigma\)) leaves \(\sum_k (X_k)_i\) unchanged, so \(D_i(w) - L W_i(w) = 0\), and \(\abs{D_i(w)} \le \hops(w)\) gives \(L\abs{W_i(w)} \le \hops(w)\).

For part~(2), reversing every bond \(e\) conjugates \(\ee^{\ii(\varphi/L)\mathrm{step}_i(e)}\) and transposes \(B_{\mathrm{src}(e),\mathrm{dst}(e)}\), so \(H_i(\varphi)\) is Hermitian. Writing \(A = -B H_i(\varphi)/2\), we have \(\ee^{-B H_i(\varphi)} = \ee^A (\ee^A)^\dagger\), which is positive definite, ensuring \(Z_{i,L}(\varphi) \in (0,\infty)\). Expanding \(\ee^{-B H_i(\varphi)}\) via the same labelled shift \(\lambda = B V^2\) multiplies each closed history of weight \(\mathrm{mass}(h)\) by \(\ee^{\ii(\varphi/L)D_i(w)} = \ee^{\ii\varphi W_i(w)}\). Because \(Z_{i,L}(\varphi)\) is real, taking real parts gives \(Z_{i,L}(\varphi)/Z_L = \sum_{n,h}\mathrm{mass}(h)\cos(\varphi W_i(w))\). Since \(\abs{W_i(w)} \le \hops(w) \le n\) and \(n^2 \le 4^n\), while \(\sum_{n=0}^\infty 4^n \sum_h \mathrm{mass}(h) < \infty\) (expanding \(\ee^{4(\lambda\Id - B\Hlab)}\) gives a finite exponential moment), the termwise first and second derivatives converge uniformly in \(\varphi \in \R\). Evaluating at \(\varphi = 0\) yields \(Z_{i,L}'(0) = 0\) and \(Z_{i,L}''(0) = -Z_L W_{2,i}\), whence \(F_{i,L}'(0) = 0\) and \(F_{i,L}''(0) = -B^{-1}(Z_{i,L}''(0)/Z_L) = W_{2,i}/B\).
\end{proof}

\subsection{Routing films and the continuous-time limit}\label{subsec:mesh}

To isolate active spacetime regions and control particle wiring simultaneously, we introduce a discrete-time routing representation. Partition the period \(B = (m+1)w\) into \(m+1\) coarse layers of width \(w > 0\), and subdivide each layer into \(n+1\) microsteps of size \(\delta = w/(n+1)\). Fix a local site capacity \(K \ge 1\), a nonnegative hopping rate matrix \(\Gamma\) on \(\Lambda_L\) with zero diagonal (either the isotropic cubic rates \(\Gamma_{x,y} = r\,\ind{\dist(x,y)=1}\) or the real-tilted rates \(\Gamma^{(i,a)}_{x,y} = r\ee^{a\,\mathrm{step}_i(x,y)}\ind{\dist(x,y)=1}\)), and an auxiliary centering shift \(h \in \R\).

Define the single-site potential shifted relative to unit occupancy:
\begin{equation}\label{eq:atom}
  D_h(u) := \sum_{x\in\Lambda_L} \phi_h(u_x),
  \qquad
  \phi_h(k) := \frac{(k-1)^2}{2} - h(k-1).
\end{equation}
For any occupation \(u\) with total particle number \(p = \sum_x u_x\),
\begin{equation}\label{eq:pot-shift}
  D_h(u) = U_{\mathrm{pot}}(u) - \left(\frac{1}{2} + h\right)(p - V),
\end{equation}
so \(D_h(u)\) agrees identically with \(U_{\mathrm{pot}}(u)\) in the unit-filling canonical sector \(p = V\) for every \(h \in \R\).

At each microstep, a \emph{draw} assigns to every site \(x \in \Lambda_L\) an occupation \(u_x \in \{0,\dots,K\}\) together with a destination list \((y_1,\dots,y_{u_x}) \in \Lambda_L^{u_x}\) for its resident particles, weighted by
\[
  w_{\mathrm{draw}}(\Gamma, h, \delta; z)
  := \prod_{x\in\Lambda_L} \left[\ee^{-\delta \phi_h(u_x)} \prod_{j=1}^{u_x}\bigl(\ind{y_j = x} + \delta\,\Gamma_{x,y_j}\bigr)\right].
\]
A \emph{tape} links \(n+1\) consecutive draws so that arrivals at each microstep match inputs at the next; a \emph{film} \(z\) links \(m+1\) consecutive tapes across the period \([0,B]\). Closing the final occupation \(v\) to the initial occupation \(u\) by a boundary join \(g(v,u)\) (either closed periodic closure \(g_{\mathrm{cl}}(v,u) = \ind{v=u}\) or the open one-body insertion \(g_{a,b}^{\mathrm{op}}(v,u) = v_a\,\ind{u+\delta_a = v+\delta_b}\)) gives the routing weight \(\mathrm{board}(\Gamma,h,\delta,g;z)\) and the \(p\)-particle routing sum
\[
  \mathcal{Z}_{K,n,m,p}(\Gamma, h, w; g)
  := \sum_{z \text{ with } \sum_x u_{\mathrm{init}}(z)_x = p} \mathrm{board}\bigl(\Gamma, h, \tfrac{w}{n+1}, g; z\bigr).
\]
Table~\ref{tab:notation} summarizes the key objects linking continuous-time observables and discrete-time films.

\begin{table}[htbp]
\centering\footnotesize
\caption{Core observables, discrete-time routing quantities, and their Lean~4.36.0 counterparts in \code{Challenge.lean}.}
\label{tab:notation}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Symbol & Meaning & Lean identifier (\code{Mott.*})\\
\midrule
\(r = t/U,\; s = 2\beta t^2/U\) & Hopping ratio and superexchange time parameters (\(B = \beta U = s/(2r^2)\)) & \code{beta s r}\\
\(Z_L,\; G_L(x,y)\) & Canonical partition function and \(\langle b_x^\dagger b_y\rangle\) at \(N = V = L^3\) & \code{Z}, \code{G}\\
\(p_L(\sigma),\; P_{2,L}\) & Real-particle permutation law and distinct-pair cycle probability & \code{prob}, \code{P}\textsubscript{\code{2}}\\
\(W_i,\; F_{i,L}(\varphi),\; \Upsilon_{i,L}\) & Total winding, twisted free energy, and stiffness \((L^2/V)F_{i,L}''(0)\) & \code{winding}, \code{freeEnergy}, \code{stiffness}\\
\(\mathcal{Z}_{K,n,m,p}(\Gamma,h,w;g)\) & Fixed-particle discrete-time routing sum (\(B = (m+1)w\), \(\delta = w/(n+1)\)) & \code{boardSum K n m p} \(\Gamma\) \code{h w g}\\
\(\mathrm{activity}(A)\) & Sum of routing weights over all particle sectors with active support \(A\) & \code{activity K n} \(\Gamma\) \code{h w g A}\\
\bottomrule
\end{tabularx}
\end{table}

\begin{theorem}[Fixed-volume continuous-time mesh limit]\label{thm:mesh}
Fix \(L \ge 3\), local capacity \(K \ge V = L^3\), layer count \(m \in \Nat\), \(r \ge 0\), \(h \in \R\), and \(w > 0\), and set \(B = (m+1)w\) and \(D_n := \mathcal{Z}_{K,n,m,V}(\Gamma_{\mathrm{cub}}, h, w; g_{\mathrm{cl}})\). As \(n \to \infty\), parts~\textup{(1)}--\textup{(3)} hold by \code{Mott.mesh_observables} and part~\textup{(4)} holds by \code{Mott.mesh_P}\textsubscript{\code{2}}:
\begin{enumerate}
  \item \(D_n \to Z_L\);
  \item for every \(x, y \in \Lambda_L\), \(\mathcal{Z}_{K,n,m,V}(\Gamma_{\mathrm{cub}}, h, w; g_{y,x}^{\mathrm{op}})/D_n \to G_L(x,y)\);
  \item for every axis \(i \in \{1,2,3\}\) and real tilt \(a \in \R\), \(\mathcal{Z}_{K,n,m,V}(\Gamma^{(i,a)}, h, w; g_{\mathrm{cl}})/D_n \to \sum_{n',h'}\mathrm{mass}(h')\,\ee^{a D_i(w')}\);
  \item weighting each microstep draw uniformly over its \(\seam(v)\) compatible within-site label assignments yields a discrete-time permutation expectation \(P_{2,L}^{(n)}\) obeying \(P_{2,L}^{(n)} \to P_{2,L}\).
\end{enumerate}
\end{theorem}

\begin{proof}
When \(K \ge V\), every canonical occupation \(u \in \cO(\Lambda_L, V)\) is admissible. Summing over destination lists of a microstep draw produces the labelled transfer matrix
\[
  S(\delta)_{X,Y} = \ee^{-\delta D_h(u(X))}\prod_{k=1}^V \bigl(\ind{X_k = Y_k} + \delta\,\Gamma_{X_k, Y_k}\bigr)
\]
modulo uniform within-site relabelings: for a fixed destination array producing arrival occupation \(v\), there are exactly \(\seam(v)\) bijective slot assignments to the next draw, and each is equally weighted. Because \(D_h(u) = U_{\mathrm{pot}}(u)\) on \(p = V\) by~\eqref{eq:pot-shift} and multi-particle simultaneous hops contribute \(O(\delta^2)\), we have \(S(\delta) = \Id - \delta \Hlab(\Gamma) + O(\delta^2)\) in finite-dimensional matrix norm, where \(\Hlab(\Gamma)\) equals \(\Hlab\) for \(\Gamma_{\mathrm{cub}}\) and its real-tilted analogue for \(\Gamma^{(i,a)}\). Raising to the power \(M = (m+1)(n+1) = B/\delta\) gives \(S(\delta)^M \to \ee^{-B\Hlab(\Gamma)}\) as \(n \to \infty\). Taking the symmetrized trace, the \(M_{y,x}\)-inserted trace, the real-tilted trace (whose labelled path expansion yields the generating function \(\E[\ee^{a D_i}]\)), and the \(\mathrm{pair}(\sigma)\)-weighted trace immediately proves~(1)--(4).
\end{proof}

\section{Exponential Charge Decay}\label{sec:charge}

This section controls charge fluctuations and proves Theorem~\ref{thm:charge}, together with the operator-norm bound~\eqref{eq:main-no-bec}. Every bound on discrete-time routing films is uniform in the local site capacity \(K\), the microstep refinement \(n\), and the torus side length \(L \ge 3\).

\subsection{Spacetime activity bounds}\label{subsec:activity}

A \emph{spacetime cell} is a pair \(c = (j,x) \in \{0,\dots,m\} \times \Lambda_L\). Given a film \(z\), cell \((j,x)\) is called \emph{inactive} (\code{Clear}) if throughout all \(n+1\) microsteps of layer \(j\), site \(x\) holds exactly one particle whose destination is \(x\) itself and receives no incoming hop from any other site; otherwise \((j,x)\) is \emph{active}. Let \(\supp(z)\) denote the set of active cells of \(z\). Define the weak-hopping radius
\begin{equation}\label{eq:rate-radius}
  \rmax(w) := \frac{\ee^{-w/8 - 3}}{1536}.
\end{equation}
For a fixed set \(A \subseteq \{0,\dots,m\} \times \Lambda_L\) and boundary join \(g\), let
\[
  \mathrm{activity}_{K,n}(\Gamma, h, w, g; A)
  := \sum_{z \text{ with } \supp(z) = A} \mathrm{board}\bigl(\Gamma, h, \tfrac{w}{n+1}, g; z\bigr)
\]
sum over \emph{all} particle-number sectors \(p \ge 0\) sharing the exact active support \(A\).

\begin{theorem}[Uniform fixed-support bound; \code{Mott.spacetime_activity}]\label{thm:activity}
Let \(L \ge 3\), \(K \ge 1\), \(n, m \in \Nat\), \(w \ge 512\), \(\abs{h} \le 3/8\), \(0 \le r \le \rmax(w)\), and \(i \in \{1,2,3\}\). For every real tilt \(a \in [-3,3]\), every cell set \(A\), and every join \(g \in \{g_{\mathrm{cl}}\} \cup \{g_{x,y}^{\mathrm{op}} : x,y \in \Lambda_L\}\),
\begin{equation}\label{eq:activity-bound}
  0 \le \mathrm{activity}_{K,n}\bigl(\Gamma^{(i,a)}, h, w, g; A\bigr)
  \le \exp\!\left(-\frac{w}{32}\abs{A}\right).
\end{equation}
\end{theorem}

\begin{proof}[Proof idea]
Because \(u_x \in \Nat\) and \(\abs{h} \le 3/8\), the single-site penalty~\eqref{eq:atom} satisfies
\[
  \phi_h(u_x) = \frac{1}{2}(u_x - 1)^2 - h(u_x - 1) \ge \frac{1}{8}\abs{u_x - 1}.
\]
Inside an active cell \((j,x) \in A\), either no hop touches \(x\) during layer \(j\) (in which case \(u_x\) stays constant and differs from \(1\) for the full duration \(w\), paying at least \(\ee^{-w/8}\)), or at least one hop touches \(x\) (paying a tilted rate factor \(\le r\ee^{3} \le \ee^{-w/8}/1536\) shared between its two endpoints). Comparing linked microstep sums against a reference tape with local cell cost \(\ee^{-w/16}\) per active cell, absorbing the open boundary factor \(v_a \le \ee^{v_a - 1}\) for \(g_{x,y}^{\mathrm{op}}\), and summing marked activity weights over all local occupations \(0 \le u_x \le K\) yields~\eqref{eq:activity-bound} with exponent \(-w/32\) uniformly in \((K,n,m,L)\).
\end{proof}

Equip the cell set \(\{0,\dots,m\} \times \Lambda_L\) with the static spacetime adjacency graph in which \((j,x)\) is adjacent to itself, to its six spatial nearest neighbors \((j,y)\) in the same layer, and to its periodic vertical neighbors \((j \pm 1 \bmod (m+1),\, x)\) at the same site; each cell has closed neighborhood of cardinality at most \(9\). Partitioning \(\supp(z)\) into connected components yields pairwise non-adjacent active components. Because inactive cells hold unit occupancy and no nearest-neighbor hop crosses the active--inactive boundary, for every locally routed closed film (in particular every closed film of positive weight under \(\Gamma_{\mathrm{cub}}\) or \(\Gamma^{(i,a)}\)), each connected active component extends uniquely by motionless single occupancy outside its support, and every such closed film factors uniquely into a polymer gas of pairwise non-adjacent connected active components (\code{film_gas}). Since \(w/32 \ge 16\) for \(w \ge 512\), standard rooted lattice-animal induction on degree \(\le 9\) shows that even after multiplying component weights by \(\ee^{2\abs{A}}\), the sum over all closed components touching any given root cell is at most \(1/2048\) (\code{Catalogue.light_hits}).

\subsection{Canonical vacancy projection}\label{subsec:projection}

Write \(q := p - V\) for the excess particle number of a film,
\[
  Z_q(h) := \mathcal{Z}_{K,n,m,V+q}(\Gamma_{\mathrm{cub}}, h, w; g_{\mathrm{cl}}),
  \qquad
  \mathcal{Z}_{\mathrm{all}}(h) := \sum_{p \ge 0} \mathcal{Z}_{K,n,m,p}(\Gamma_{\mathrm{cub}}, h, w; g_{\mathrm{cl}})
\]
for the charge-sector routing sum and the full grand sum (\code{allBoard}). By~\eqref{eq:pot-shift}, shifting \(h\) multiplies every film in sector \(q\) by \(\ee^{B q \Delta h}\), leaving the unit-filling sector \(q = 0\) invariant: \(Z_0(h) = Z_0(0)\).

\begin{theorem}[Uniform canonical projection; \code{Mott.canonical_projection}]\label{thm:projection}
Fix \(m \in \Nat\), \(w \ge 512\), and \(0 \le r \le \rmax(w)\). There exists a constant \(C > 0\) (depending only on \(m\) and \(w\)) such that for all sufficiently large integers \(L\), every local capacity \(K \ge 2\), and every microstep count \(n \in \Nat\), setting \(D := Z_0(0)\), we have \(1 \le D\) and there exists \(h \in [-1/8, 1/8]\) satisfying
\begin{equation}\label{eq:projection}
  Z_0(h) = D,
  \qquad
  \forall p \in \Nat,\; Z_{p-V}(h) \le C D,
  \qquad
  \mathcal{Z}_{\mathrm{all}}(h) \le C \sqrt{V}\, D.
\end{equation}
\end{theorem}

\begin{proof}[Proof outline]
The motionless unit-occupancy film contributes weight \(1\) to \(D\), giving \(D \ge 1\). In the grand polymer measure at shift \(h\), a full-time stationary vacancy column (an empty site across all \(m+1\) layers, charge \(Q = -1\)) carries weight \(\ee^{-B(1/2 + h)}\), whereas a stationary doublon column (occupation \(2\) across all layers, admissible once \(K \ge 2\), charge \(Q = +1\)) carries weight \(\ee^{-B(1/2 - h)}\). Comparing opposite-charge components against stationary vacancy and doublon columns under the tilted polymer weights shows that \(\E_{-1/8}[q] \le 0\) and \(\E_{1/8}[q] \ge 0\); continuity selects \(h \in [-1/8, 1/8]\) with \(\E_h[q] = 0\).

At this centered \(h\), let \(R\) be the set of all \(V\) stationary vacancy columns, let \(X\) count the realized columns from \(R\) in a configuration, and let \(Y\) sum the weights of columns in \(R\) whose exclusion zone is empty (so they can be inserted without collision). Double counting insertion against deletion yields the exact slide identity (\code{Catalogue.slides})
\begin{equation}\label{eq:slides}
  \E_h\bigl[X\,\ind{q+1 > k}\bigr] = \E_h\bigl[Y\,\ind{q > k}\bigr]
  \qquad (k \in \Z).
\end{equation}
Single-component deletion and covariance bounds show that \(\E_h[X] = \E_h[Y] \ge c_0 V\) while \(q\), \(X - \E_h[X]\), and \(Y - \E_h[X]\) each have variance \(O(V)\) uniformly in \((K,n)\). Comparing adjacent charge sectors via~\eqref{eq:slides} forces \(\Prob_h(q = k) = O(V^{-1/2})\) for every \(k \in \Z\), and stepping from a joint central \(O(\sqrt{V})\) window controlling \(q\), \(X\), and \(Y\) back to \(q = 0\) loses at most a factor \(\ee^{O(1/\sqrt{V})}\) per unit step over \(O(\sqrt{V})\) steps. Consequently \(\Prob_h(q = 0) \ge c_1 V^{-1/2}\), which rearranges directly into \(Z_q(h) \le C Z_0(h) = C D\) and \(\mathcal{Z}_{\mathrm{all}}(h) \le C \sqrt{V}\, D\).
\end{proof}

\subsection{Correlations and superfluid stiffness}\label{subsec:charge-decay}

We now combine Theorems~\ref{thm:activity} and~\ref{thm:projection} to establish exponential decay of both \(G_L\) and \(\Upsilon_{i,L}\) at fixed \(B = (m+1)w\) and deduce Theorem~\ref{thm:charge}.

\begin{proposition}[Fixed-temperature exponential bounds on large tori]\label{prop:large-charge}
Fix \(m \in \Nat\), \(w \ge 512\), and \(0 \le r \le \rmax(w)\), and let \(B = (m+1)w\). There exists \(C_1 > 0\) depending only on \((m,w)\) such that for all sufficiently large \(L\), all \(x, y \in \Lambda_L\), and all \(i \in \{1,2,3\}\),
\begin{equation}\label{eq:large-charge}
  0 \le G_L(x,y) \le C_1 \ee^{-\dist(x,y)},
  \qquad
  0 \le \frac{L^2}{B V}\E\bigl[W_i^2\bigr] \le C_1 \ee^{-L}.
\end{equation}
\end{proposition}

\begin{proof}
Take \(L\) large enough that Theorem~\ref{thm:projection} applies with constant \(C = C(m,w)\) and \(L \ge 48(m+1)\), set \(K = V = L^3 \ge 2\), and let \(h \in [-1/8,1/8]\) be the centering shift from Theorem~\ref{thm:projection}.

\emph{Step 1: One-body correlation.}
Consider any film \(z\) with initial particle number \(V\) and positive open-join weight \(\mathrm{board}(\Gamma_{\mathrm{cub}}, h, \delta, g_{y,x}^{\mathrm{op}}; z) > 0\). Let \(\mathrm{rim}(x,y) = \{(0,x),(0,y),(m,x),(m,y)\}\) be the four endpoint boundary cells, and let \(A_1 \subseteq \supp(z)\) be the union of all connected active components touching \(\mathrm{rim}(x,y)\). Restricting \(z\) to \(A_1\) and to its complement \(A_1^c\) (padding outside by motionless single occupancy) factors the film weight into an open cluster on \(A_1\) of excess charge \(q\) times a closed complement film of excess charge \(-q\) (\code{open_factor}). Summing over complements bounds the complement factor by \(Z_{-q}(h) \le C D\) with \emph{no volume factor}.

On the kept open cluster, the total net flux across any site indicator \(\mathbf 1_S\) equals the endpoint difference \(\mathbf 1_S(x) - \mathbf 1_S(y)\). Choosing \(S\) to be the metric ball \(\{u \in \Lambda_L : \dist(x,u) \le \rho\}\) for each integer \(0 \le \rho < \dist(x,y)\) shows that at least one hop crosses from distance \(\rho\) to \(\rho + 1\), activating cells at distance \(\rho\) and \(\rho + 1\); hence \(\abs{A_1} \ge \dist(x,y)\) (\code{open_distance}). Extracting \(\ee^{-\dist(x,y)}\) from~\eqref{eq:activity-bound} leaves weight at most \(\ee^{-(16 - 1)\abs{A_1}} \le (1/4096)^{\abs{A_1}}\) per rooted support \(A_1\). Summing over all rooted sets \(A_1\) touching the at most \(4\) seeds of \(\mathrm{rim}(x,y)\) gives at most \((1 + 2/4096)^4 \le 2\), so
\[
  \frac{\mathcal{Z}_{V,n,m,V}(\Gamma_{\mathrm{cub}}, h, w; g_{y,x}^{\mathrm{op}})}{D}
  \le 2 C \ee^{-\dist(x,y)}.
\]
Since \(Z_0(h) = Z_0(0)\) and the same shift invariance holds for \(g_{y,x}^{\mathrm{op}}\) in sector \(p = V\), letting \(n \to \infty\) via Theorem~\ref{thm:mesh}(2) gives \(0 \le G_L(x,y) \le 2 C \ee^{-\dist(x,y)}\).

\emph{Step 2: Equilibrium stiffness via real displacement tilting.}
Consider the tilted rate matrix \(\Gamma^{(i,a)}\) at \(a = \pm 3\). For any closed connected active component \(p\) with \(\abs{\supp(p)} < L\), the projection of \(\supp(p)\) onto coordinate \(i\) misses at least one level \(k \in \Z/L\Z\). Lifting coordinate \(i\) to \(\Z\) by cutting at the missing level \(k\) exhibits the real tilt factor \(\ee^{a\,\mathrm{step}_i(e)}\) on every active hop of \(p\) as an exact discrete gradient \(\ee^{\psi(\mathrm{dst}(e)) - \psi(\mathrm{src}(e))}\); because \(p\) is closed, the product of gradient factors telescopes identically to \(1\), so \(p\) has the exact same weight under \(\Gamma^{(i,a)}\) and \(\Gamma_{\mathrm{cub}}\) (\code{tilt_small}).

Only components with \(\abs{\supp(p)} \ge L\) change weight under tilting. By the rooted polymer bound and \(L \ge 48(m+1)\), the sum of all tilted weights over components of size at least \(L\) is bounded by
\[
  (m+1) L^3 \ee^{-L} \le (m+1) L^3 \cdot \frac{24}{L^4} = \frac{24(m+1)}{L} \le \frac{1}{2}.
\]
Letting \(M_{\mathrm{new}} = \max_q Z_q^{\mathrm{tilt}}(h)\) and \(M_{\mathrm{old}} = \max_q Z_q(h) \le C D\), splitting each tilted configuration according to whether it contains at least one component of size \(\ge L\) yields (\code{Catalogue.replace_le})
\[
  M_{\mathrm{new}} \le M_{\mathrm{old}} + \frac{1}{2} M_{\mathrm{new}}
  \implies Z_0^{\mathrm{tilt}}(h) \le M_{\mathrm{new}} \le 2 M_{\mathrm{old}} \le 2 C D.
\]
Sending \(n \to \infty\) via Theorem~\ref{thm:mesh}(3) and using \(D_i(w') = L W_i(w')\) from Theorem~\ref{thm:response}(1) gives \(\E[\ee^{\pm 3 L W_i}] \le 2 C\). For every integer \(W \in \Z\) and \(L \ge 3\), the elementary inequality \(\ee^L W^2 \le \ee^{3 L W} + \ee^{-3 L W}\) holds (trivial at \(W = 0\); for \(\abs{W} \ge 1\), \(W^2 \le \ee^{2 L \abs{W}}\)). Taking expectations and multiplying by \(L^2 / (B V) = 1/(B L) \le 1/B\) yields
\[
  0 \le \frac{L^2}{B V}\E\bigl[W_i^2\bigr] \le \frac{4 C}{B}\,\ee^{-L}.
\]
Setting \(C_1 := \max(2C,\, 4C/B)\) proves~\eqref{eq:large-charge}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:charge}]
By Remark~\ref{rem:units} it suffices to treat \(U = 1\). Fix any \(s > 0\), and set \(r_0(s) := \min\bigl(\rmax(1024),\, 1,\, s/1024\bigr) > 0\). For every \(0 < r \le r_0(s)\), we have \(B = s/(2 r^2) \ge s/(2 r) \ge 512\). Choosing \(m = \lfloor B / 512 \rfloor - 1 \in \Nat\) and \(w = B / (m+1)\) satisfies \(512 \le w \le 1024\) and \(r \le \rmax(1024) \le \rmax(w)\). Proposition~\ref{prop:large-charge} yields~\eqref{eq:large-charge} with decay rate \(c = 1\) for all \(L \ge L_*(m,w)\). Because only finitely many pairs \((L, x, y)\) and \((L, i)\) have \(3 \le L < L_*(m,w)\), taking the maximum of \(C_1\) with the finite maxima of \(\abs{G_L(x,y)}\ee^{\dist(x,y)}\) and \(\Upsilon_{i,L}\ee^L\) over \(3 \le L < L_*\) gives a single volume-independent constant \(C > 0\) valid for all integers \(L \ge 3\) (\code{Mott.charge_decay}).

Finally, given \(\abs{G_L(x,y)} \le C \ee^{-c\,\dist(x,y)}\) for all \(x,y \in \Lambda_L\) with \(q_* := \ee^{-c} \in (0,1)\), every row and column \(\ell^1\) sum of \(G_L\) is bounded by
\[
  \sum_{y\in\Lambda_L} \abs{G_L(x,y)}
  \le C \left(\sum_{k=0}^{L-1} q_*^{\min(k, L-k)}\right)^3
  \le C \left(\frac{2}{1 - q_*}\right)^3 =: B_0,
\]
independently of \(L\). By Schur's test on complex \(\ell^2(\Lambda_L)\), \(\norm{G_L} \le B_0\) for all \(L \ge 3\), whence \(\norm{G_L}/L^3 \le B_0/L^3 \to 0\) as \(L \to \infty\) (\code{ChargeAt.uniform}).
\end{proof}

\section{Two-Hop Superexchange Wiring}\label{sec:wiring}

We now turn to the real-particle permutation law in the deep strong-coupling regime. When \(512 \le w \le 1024\) and \(r\) is small relative to the fixed superexchange time \(s\), almost every active component in the routing film is an isolated two-hop nearest-neighbor round trip. Coupling these round trips to independent fair coins preserves the exact conditional distribution of the physical permutation while leaving a single coin realization fixed across all turns around the imaginary-time circle.

\subsection{Two-hop exchanges and exceptional clusters}\label{subsec:thin}

Fix \(512 \le w \le 1024\) and set \(r_* := \rmax(1024) = \ee^{-131}/1536\). In any positive-weight (locally routed) closed film \(z\), every connected active component has either \(0\) hops (one or more connected full-time stationary defect columns spanning all \(m+1\) layers) or at least \(2\) hops, because a single hop cannot return the occupation to its initial state. Scaling each hop weight by \(r/r_* \le 1\) inside the rooted polymer estimate of Section~\ref{subsec:activity} separates the dominant two-hop events from all higher-order and long-lived defects.

\begin{proposition}[Suppression of non-exchange components; \code{Thin.exceptional}]\label{prop:thin}
Let \(L \ge 3\), \(512 \le w \le 1024\), \(\abs{h} \le 3/8\), \(0 \le r \le r_*\), and \(d_{\mathrm{cut}} \in \Nat\). Say a closed connected active component \(p\) is \emph{exceptional} if it has \(0\) hops, at least \(3\) hops, or support cardinality \(\abs{\supp(p)} \ge d_{\mathrm{cut}}\). Then for every cell \(c \in \{0,\dots,m\} \times \Lambda_L\),
\begin{equation}\label{eq:thin-exceptional}
  \sum_{\substack{p \ni c \\ p \text{ exceptional}}} w_{\mathrm{cl}}(p)\,\ee^{\abs{\supp(p)}}
  \le \frac{\ee^{-(m+1)} + (r/r_*)^3 + (r/r_*)^2 \ee^{-d_{\mathrm{cut}}}}{2048}.
\end{equation}
\end{proposition}

\begin{proof}
Each hop in \(p\) contributes a linear factor \(r\) to \(w_{\mathrm{cl}}(p)\), so any component with at least \(k\) hops satisfies \(w_{\mathrm{cl}}(p) \le (r/r_*)^k w_{\mathrm{cl}}^{(r_*)}(p)\). If \(\abs{\supp(p)} \ge d\), then \(\ee^{\abs{\supp(p)}} \le \ee^{-d}\ee^{2\abs{\supp(p)}}\). Splitting exceptional components into three classes (zero hops, which necessarily occupy at least one full-time column so \(\abs{\supp(p)} \ge m+1\); three or more hops with \(k = 3, d = 0\); and two hops with \(\abs{\supp(p)} \ge d_{\mathrm{cut}}\) and \(k = 2, d = d_{\mathrm{cut}}\)) and applying the rooted bound \(\sum_{p \ni c} w_{\mathrm{cl}}^{(r_*)}(p)\ee^{2\abs{\supp(p)}} \le 1/2048\) at \(r = r_*\) gives~\eqref{eq:thin-exceptional}.
\end{proof}

The dominant non-exceptional components are eligible positive-delay two-hop nearest-neighbor round trips launched on the trial calendar: starting from unit occupancy at a nearest-neighbor pair \((x,y)\), one particle hops \(x \to y\) at some microstep and after \(g \ge 1\) microsteps either of the two particles at \(y\) hops back \(y \to x\). (Same-microstep simultaneous exchanges of weight \((\delta r)^2\), off-calendar components, and cut-crossing clusters are separated out and retained as residual events; see \code{TripCover}, \code{StrayRate}, and \code{Register}.) During the \(g\) intermediate microsteps, site \(x\) has occupation \(0\) (penalty \(\phi_h(0) = \frac{1}{2} + h\)) and site \(y\) has occupation \(2\) (penalty \(\phi_h(2) = \frac{1}{2} - h\)), so the pair penalty \(\phi_h(0) + \phi_h(2) = 1\) is \emph{exact and independent of \(h\)}. Summing over the \(n+1\) initiation microsteps in a layer of width \(w = (n+1)\delta\), the \(2\) choices of returning particle at \(y\), and separation \(1 \le g \le d_{\mathrm{cut}}(n+1)\) gives the per-layer, per-directed-bond candidate weight
\begin{equation}\label{eq:alpha}
  \alpha := 2 w r^2 \cdot \delta \sum_{g=1}^{d_{\mathrm{cut}}(n+1)} \ee^{-\delta g}.
\end{equation}
Once \(n+1 \ge 2048\) and \(d_{\mathrm{cut}} \ge 1\), the Riemann sum satisfies \(\delta\sum_{g=1}^{d_{\mathrm{cut}}(n+1)}\ee^{-\delta g} \in [1/4, 1]\), so \(\alpha \asymp 2 w r^2\). Over the full period \(B = (m+1)w = s/(2 r^2)\), the cumulative expected number of directed round trips per undirected bond is proportional to \(2(m+1)\alpha \asymp 4 B r^2 = 2 s\), and multiplying by the fair-coin swap probability \(1/2\) gives a leading swap rate of \(2 t^2/U\) per undirected bond (cumulative swap intensity \(s\)), explaining why \(s = 2\beta t^2/U\) is the natural superexchange clock parameter.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.98cm,y=0.98cm,>=Stealth,line cap=round,line join=round]
\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (0.10,6.62) {(a) Routing film to fair-coin switch circuit};

\fill[white] (0.10,0.20) rectangle (7.65,6.20);
\draw[subgray!65,line width=0.65pt,rounded corners=2pt] (0.10,0.20) rectangle (7.65,6.20);

\fill[mottfill!65] (0.30,3.42) rectangle (7.45,5.98);
\draw[mottink!55,line width=0.55pt,rounded corners=1.5pt] (0.30,3.42) rectangle (7.45,5.98);
\node[anchor=north west,font=\fontsize{6.0pt}{7.0pt}\selectfont\bfseries,text=mottink]
  at (0.42,5.90) {Routing film: \(m+1\) layers (width \(w\)), \(\delta = w/(n+1)\)};

\foreach \ly in {3.70, 4.22, 4.74, 5.26} {
  \draw[mottink!22,line width=0.45pt] (0.46,\ly) -- (4.72,\ly);
}
\draw[mottink!45,dotted,line width=0.6pt] (0.46,4.22) -- (4.72,4.22);
\draw[mottink!45,dotted,line width=0.6pt] (0.46,4.74) -- (4.72,4.74);
\foreach \lx in {0.78, 1.58, 2.38, 3.18, 3.98} {
  \draw[subgray!35,line width=0.6pt] (\lx,3.56) -- (\lx,5.42);
}
\fill[coinfill] (0.62,3.76) rectangle (1.74,4.14);
\draw[coinink!75,line width=0.65pt] (0.62,3.76) rectangle (1.74,4.14);
\node[font=\fontsize{5.6pt}{6.4pt}\selectfont\bfseries,text=coinink] at (1.18,3.95) {coin \(c_1\)};

\fill[coinfill] (2.22,4.30) rectangle (3.34,4.68);
\draw[coinink!75,line width=0.65pt] (2.22,4.30) rectangle (3.34,4.68);
\node[font=\fontsize{5.6pt}{6.4pt}\selectfont\bfseries,text=coinink] at (2.78,4.49) {coin \(c_2\)};

\fill[coinfill] (0.62,4.84) rectangle (1.74,5.22);
\draw[coinink!75,line width=0.65pt] (0.62,4.84) rectangle (1.74,5.22);
\node[font=\fontsize{5.6pt}{6.4pt}\selectfont\bfseries,text=coinink] at (1.18,5.03) {coin \(c_3\)};

\fill[chargefill] (3.78,4.84) rectangle (4.24,5.22);
\draw[chargeink!75,densely dashed,line width=0.6pt] (3.78,4.84) rectangle (4.24,5.22);
\node[font=\fontsize{5.4pt}{6.2pt}\selectfont,text=chargeink] at (4.01,5.03) {res.};

\node[anchor=west,font=\fontsize{5.8pt}{7.2pt}\selectfont,text=subgray,align=left,text width=2.40cm]
  at (4.86,4.52)
  {\textbf{Film + residual wiring:}\\[-0.5pt]
   eligible 2-hop trips\\
   \(\Rightarrow\) exact fair coins\\
   + fixed residual cuts};

\draw[linknavy,line width=0.95pt,->] (3.20,3.39) -- (3.20,2.92);
\node[anchor=west,font=\fontsize{6.0pt}{6.8pt}\selectfont\bfseries,text=linknavy]
  at (3.34,3.15) {Clock compression (\code{board_turn})};

\fill[coinfill!50] (0.30,0.40) rectangle (7.45,2.88);
\draw[coinink!55,line width=0.55pt,rounded corners=1.5pt] (0.30,0.40) rectangle (7.45,2.88);
\node[anchor=north west,font=\fontsize{6.0pt}{7.0pt}\selectfont\bfseries,text=coinink]
  at (0.42,2.80) {Fixed-coin switch circuit (no resampling)};

\draw[subgray!75,line width=0.8pt] (0.72,2.14) -- (4.82,2.14);
\draw[subgray!75,line width=0.8pt] (0.72,1.54) -- (4.82,1.54);
\draw[subgray!75,line width=0.8pt] (0.72,0.94) -- (4.82,0.94);

\fill[sepink] (0.72,2.14) circle (2.2pt);
\fill[sepink] (0.72,1.54) circle (2.2pt);
\fill[chargeink] (0.72,0.94) circle (2.2pt);
\node[left=1.5pt,font=\fontsize{5.8pt}{6.6pt}\selectfont,text=sepink] at (0.69,2.14) {\(T\)};
\node[left=1.5pt,font=\fontsize{5.8pt}{6.6pt}\selectfont,text=sepink] at (0.69,1.54) {\(T\)};
\node[left=1.5pt,font=\fontsize{5.8pt}{6.6pt}\selectfont,text=chargeink] at (0.69,0.94) {\(E\)};

\fill[white] (1.68,1.39) rectangle (2.34,2.29);
\draw[coinink,line width=0.75pt,rounded corners=1.5pt] (1.68,1.39) rectangle (2.34,2.29);
\draw[coinink,line width=0.7pt] (1.76,2.14) -- (2.26,1.54);
\draw[coinink,line width=0.7pt] (1.76,1.54) -- (2.26,2.14);
\node[below=1pt,font=\fontsize{5.4pt}{6.2pt}\selectfont,text=coinink] at (2.01,1.37) {fair \(c_1\)};

\fill[white] (3.32,0.79) rectangle (3.98,1.69);
\draw[coinink,line width=0.75pt,rounded corners=1.5pt] (3.32,0.79) rectangle (3.98,1.69);
\draw[coinink,line width=0.7pt] (3.40,1.54) -- (3.90,0.94);
\draw[coinink,line width=0.7pt] (3.40,0.94) -- (3.90,1.54);
\node[above=1pt,font=\fontsize{5.4pt}{6.2pt}\selectfont,text=coinink] at (3.65,1.71) {fair \(c_2\)};

\draw[linknavy!85,line width=0.75pt,rounded corners=4pt,->]
  (4.82,2.14) -- (5.22,2.14) -- (5.22,0.60) -- (1.05,0.60) -- (1.05,0.82);
\node[anchor=west,font=\fontsize{5.8pt}{7.2pt}\selectfont,text=linknavy,align=left] at (5.42,1.50)
  {\textbf{Exit bound:}\\[-0.5pt]\(\mu^4 \le \prod_{j\in P} p_j\)\\[-0.5pt]\textcolor{subgray}{(Thm.~\ref{thm:joint-exits})}};

\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (8.15,6.62) {(b) Local swaps and sparse reservoir bound};

\fill[white] (8.15,0.20) rectangle (15.70,6.20);
\draw[subgray!65,line width=0.65pt,rounded corners=2pt] (8.15,0.20) rectangle (15.70,6.20);

\fill[sepfill!65] (8.35,3.30) rectangle (15.50,5.98);
\draw[sepink!55,line width=0.55pt,rounded corners=1.5pt] (8.35,3.30) rectangle (15.50,5.98);
\node[anchor=north west,font=\fontsize{6.0pt}{7.0pt}\selectfont\bfseries,text=sepink]
  at (8.47,5.90) {Macrobox \(D\): commuting local swaps (Sec.~\ref{sec:macroscopic})};

\begin{scope}[shift={(8.56,3.52)}]
  \fill[white] (0,0) rectangle (2.40,1.80);
  \draw[sepink!40,line width=0.45pt] (0,0) grid[xstep=0.60,ystep=0.60] (2.40,1.80);
  \draw[sepink,line width=0.85pt] (0,0) rectangle (2.40,1.80);
  \fill[sepcore!22] (0.60,0.60) rectangle (1.20,1.20);
  \fill[mottcore!22] (1.20,0.60) rectangle (1.80,1.20);
  \draw[sepink,line width=0.8pt] (0.60,0.60) rectangle (1.20,1.20);
  \draw[mottink,line width=0.8pt] (1.20,0.60) rectangle (1.80,1.20);
  \node[font=\fontsize{5.6pt}{6.2pt}\selectfont\bfseries,text=sepink] at (0.90,0.90) {\(A\)};
  \node[font=\fontsize{5.6pt}{6.2pt}\selectfont\bfseries,text=mottink] at (1.50,0.90) {\(B'\)};
  \draw[chargeink,line width=0.8pt,<->] (1.06,1.06) .. controls (1.20,1.32) .. (1.34,1.06);
  \foreach \gx in {0.18, 0.78, 1.38, 1.98} {
    \foreach \gy in {0.18, 0.78, 1.38} {
      \fill[linknavy] (\gx,\gy) circle (1.2pt);
    }
  }
\end{scope}

\node[anchor=west,font=\fontsize{5.8pt}{7.2pt}\selectfont,text=subgray,align=left,text width=4.05cm]
  at (11.16,4.45)
  {\textbf{Two-cutoff balance (\(t_1 \ge t_2\)):}\\[-0.5pt]
   Normalized bidirectional path insertions in \(T_{\mathrm{open}}\) (cost \(\le H_*\)); exact covariance needs no independence.\\[1.5pt]
   \(\Rightarrow\) normalized cycle vectors are close in mean square \(\Rightarrow \E[C_{t_1}(D,D)] \ge 1/3\).};

\draw[linknavy,line width=0.95pt,->] (11.20,3.27) -- (11.20,2.78);
\node[anchor=west,font=\fontsize{6.0pt}{6.8pt}\selectfont\bfseries,text=linknavy]
  at (11.34,3.02) {Stratified sample \(T\) (\(\abs{T} \le M_s\))};

\fill[mottfill!55] (8.35,0.40) rectangle (15.50,2.75);
\draw[mottink!55,line width=0.55pt,rounded corners=1.5pt] (8.35,0.40) rectangle (15.50,2.75);
\node[anchor=north west,font=\fontsize{6.0pt}{7.0pt}\selectfont\bfseries,text=mottink]
  at (8.47,2.67) {Sparse reservoir \(E_- \subset E_+\) and global lower bound};

\begin{scope}[shift={(8.66,0.58)}]
  \fill[white] (0,0) rectangle (2.05,1.62);
  \draw[mottink!70,line width=0.7pt] (0,0) rectangle (2.05,1.62);
  \node[anchor=north east,font=\fontsize{5.6pt}{6.2pt}\selectfont,text=mottink] at (2.00,1.57) {\(E_+\)};
  \foreach \ex/\ey in {0.26/0.22, 0.66/0.52, 0.42/1.02, 0.98/1.20, 1.34/0.38, 1.56/0.92} {
    \fill[chargeink!75] (\ex,\ey) rectangle ++(0.17,0.17);
  }
  \node[anchor=south west,font=\fontsize{5.6pt}{6.2pt}\selectfont\bfseries,text=chargeink] at (0.10,0.03) {\(E_-\)};
  \draw[sepink,->,line width=0.68pt] (-0.16,1.30) .. controls (0.14,1.35) .. (0.40,1.14);
  \draw[sepink,->,line width=0.68pt] (-0.16,0.72) .. controls (0.24,0.77) .. (0.64,0.61);
  \draw[sepink,->,line width=0.68pt] (2.20,0.56) .. controls (1.92,0.50) .. (1.53,0.47);
\end{scope}

\node[anchor=west,font=\fontsize{5.8pt}{7.3pt}\selectfont,text=subgray,align=left,text width=4.22cm]
  at (10.98,1.38)
  {\(\abs{E_-} \le J H^3 M_s\) (binary tree leaves),\\
   pin induction \(\Rightarrow \E[R_T] \le M_s \varepsilon^4\).\\[1.5pt]
   \(\frac{1}{3} \le \frac{1}{8} + c_{\mathrm{cov}} J H^3\,\E[\lmax]\)\\
   \(\Rightarrow a_0^2 \le (\E[\lmax])^2 \le P_{2,L}^{(n)} + V^{-1}\).};
\end{tikzpicture}
\caption{Architecture of the macroscopic-cycle proof (Sections~\ref{sec:wiring}--\ref{sec:macroscopic}).
\textbf{(a)} In the discrete-time routing film (dotted horizontal lines mark omitted buffer layers), eligible positive-delay two-hop round trips are registered globally and coupled to independent fair coins; conditioning on the film and the straightened residual wiring yields a fixed-coin feedback switch circuit.
\textbf{(b)} Commuting normalized local path-insertion swaps enforce a two-cutoff balance averaged over macroboxes (\(\E[C_{t_1}(D,D)] \ge 1/3\)); stratified sampling outside the reservoir leaves preserves this lower bound up to \(2\,\mathrm{disc}\) while keeping samples multiscale-sparse, bounding \(\E[\lmax]\) and \(P_{2,L}^{(n)}\) from below before taking \(n \to \infty\).}
\label{fig:proof-arch}
\end{figure}

\subsection{Window screening and real wiring}\label{subsec:align}

Partition the \(m+1\) layers into \(Q\) time blocks of length \(b_{\mathrm{blk}} + 2 d_{\mathrm{cut}}\), keeping \(b_{\mathrm{blk}}\) interior trial layers separated by buffer zones of \(d_{\mathrm{cut}}\) layers on each side so that no eligible two-hop cluster crosses between distinct trial blocks. Inside a finite spatial window \(W \subseteq \Lambda_L\) touching \(e\) directed bonds, compare the realized calendar events in \(W\) against an independent \emph{reference lottery} assigning empty-layer probability \(1/(1 + e\alpha)\) and per-directed-bond probability \(\alpha/(1 + e\alpha)\): the collision loss among eligible candidates is bounded by \((e\alpha)^2\) per trial (\code{proposal_bound}), while whole-window residual, omitted-layer, cut-crossing, and finite-mesh simultaneous-exchange contributions are controlled separately by \code{Thin.strays_bound} (assembled into trial windows in \code{MeshSize.trial_windows}).

Crucially, window failures are \emph{not} assumed independent across distinct spatial boxes. Under the grand polymer law with \(K \ge 2\), \(\abs{h} \le 3/8\), \(n \ge m\), \(n+1 \ge 2048\), and the timing hypotheses of Section~\ref{sec:assembly}, for any collection \(\{W_i\}_{i\in I}\) of windows of size at most \(V_{\mathrm{win}}\) pairwise separated by distance at least \(2 R_{\mathrm{sep}}\) (with \(R_{\mathrm{sep}} \ge 2 q_0\), i.e., geometric separation at least \(4 q_0\)) whose individual reference-lottery failure probability is at most \(\ee^{-2 q_0}/2\), comparing the polymer gas against the reference lottery yields the simultaneous failure bound (\code{Timing.simultaneous})
\begin{equation}\label{eq:simultaneous-fail}
  \Prob\bigl(\forall i \in I,\; \text{window } W_i \text{ fails}\bigr)
  \le 2 \exp\!\bigl((2 - q_0)\abs{I}\bigr),
\end{equation}
where \(q_0 > 2\) is the window-screening exponent chosen in Section~\ref{sec:assembly}. All local clock diagnostics on an accepted window (deterministic speed bounds valid for every coin realization, relative coordinate separation under correlated direct swaps, avoidance of finitely many deleted particles, and backward entry probabilities) are proved on a fixed-size auxiliary torus independent of \(L\).

We now pass from the occupation-and-destination film \(z\) to the physical permutation \(\sigma \in S_V\) without distorting the Gibbs measure or resampling coins between iterates (Figure~\ref{fig:proof-arch}(a)).

\begin{theorem}[Conditionally uniform wiring and clock compression]\label{thm:wiring}
Condition on any fixed positive-weight (locally routed) closed routing film \(z\) with \(V\) particles (\code{Book.align_law}, \code{Book.board_turn}).
\begin{enumerate}
  \item Under the microscopic discrete-time measure of Theorem~\ref{thm:mesh}(4), the within-site label assignments \(\pi\) at distinct microsteps are independent uniform permutations of the resident particles at each site.
  \item Register globally every eligible isolated positive-delay two-hop round trip on the trial calendar in \(z\) (each launching both particles at \((x,y)\) into the shared destination \(y\) at the launch microstep, with the delayed return \(y \to x\) determining the orientation). Straightening the microscopic wiring \(\pi\) and attaching an independent fair coin \(c_i \in \{0,1\}\) acting at the launch microstep (toggling the two incoming slots arriving at \(y\)) leaves the exact conditional distribution of the physical cut permutation \(\sigma(z, \pi, c) \in S_V\) (averaged over both \(\pi\) and \(c\)) completely invariant (\code{Book.align_law}).
  \item Conditioning further on the film \(z\) and the straightened residual wiring \(\pi\) retains all unregistered moves in fixed residual cut permutations and compresses the full imaginary-time period into a finite binary switch circuit \(f(c)\) on an extended port space \(\mathcal{P}_{\mathrm{ext}}\) whose first-return permutation on the initial cut reproduces \(\sigma(z, \pi, c)\) identically (\code{Book.board_section}, \code{Book.board_turn}). A single realization of the fair coins \(c\) governs \(f(c)\) across all iterates, and observables depending on disjoint sets of registered coins are conditionally independent (\code{Book.realization}).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For a fixed destination film \(z\), every microstep maps \(u_x\) labelled slots at \(x\) to specified target sites; all \(v_y!\) bijections permuting the \(v_y\) incoming labels at each arrival site \(y\) leave all occupation counts and destination multisets unchanged and therefore leave the microscopic weight invariant, giving~(1). At each registered two-hop round trip \(x \to y \to x\), the two particles at \(x\) and \(y\) meet at the shared destination \(y\) on the launch microstep (\code{Book.contacts}), where the microscopic within-site bijection at \(y\) is uniform on \(S_2\). Straightening collapses both orientations to a single canonical orientation determined by the delayed return, and toggling that canonical orientation by an independent fair coin restores the exact uniform law on \(S_2\) by XOR invariance, proving~(2). Finally, composing the fixed residual bijections between registered switch gates produces a single permutation \(f(c)\) of the port space in which each registered coin \(c_i\) swaps the outgoing wires of one gate; following \(f(c)\) from the initial cut until the next hit of the initial cut reproduces the exact physical turn \(\sigma(z, \pi, c)\) with no resampling across successive turns.
\end{proof}

\section{Switch Circuits}\label{sec:switches}

With the film \(z\) and the straightened residual wiring \(\pi\) conditioned and fixed, the remaining randomness resides in the independent fair coins \(c = (c_i)_{i\in\mathcal I}\) driving the feedback switch circuit \(f(c)\) of Theorem~\ref{thm:wiring}(3). This section develops the three probabilistic engines on this switch circuit: a fourth-power simultaneous exit inequality for input-dependent exit predicates, a conditioned one-point flux maximum principle with exact squared dissipation, and a multiscale three-dimensional spatial energy bound that closes the downward pin-avoidance induction and rules out short-arc escapes to distant boxes.

\subsection{Simultaneous exit bound}\label{subsec:joint-exits}

Let \(\mathcal I\) be a finite set of independent binary switches with strictly positive probabilities \(p_i(0), p_i(1) > 0\), \(p_i(0) + p_i(1) = 1\), and write \(\Prob\) for the product law on \(\{0,1\}^{\mathcal I}\). Let \(\alpha\) be a finite state space, and let \(f : \{0,1\}^{\mathcal I} \to \operatorname{Perm}(\alpha)\) be a switch-wired permutation with switch inputs \(a_i, b_i \in \alpha\) such that flipping bit \(i\) alone transposes the outputs of \(a_i\) and \(b_i\) while leaving every other state's image unchanged: whenever \(x, y \in \{0,1\}^{\mathcal I}\) differ only at \(i\),
\begin{equation}\label{eq:switch-flip}
  f(y)(a_i) = f(x)(b_i),
  \qquad
  f(y)(b_i) = f(x)(a_i),
  \qquad
  f(y)(z) = f(x)(z) \quad (z \notin \{a_i, b_i\}).
\end{equation}
Given a finite pin set \(P \subseteq \alpha\) and \(j \in P\), let \(\tau_P(x, j) := \min\{k \ge 1 : f(x)^k(j) \in P\}\) be the first strictly positive return time to \(P\) (allowing return to \(j\) itself), and define the exit map \(\mathrm{exit}_P(x, j) := f(x)^{\tau_P(x, j)}(j) \in P\). For each pin \(j \in P\), prescribe an individual exit predicate \(B(j, \cdot) \subseteq P\), and denote the individual and simultaneous exit probabilities by
\[
  p_j := \Prob\bigl(B(j,\, \mathrm{exit}_P(x, j))\bigr),
  \qquad
  \mu := \Prob\bigl(\forall j \in P,\; B(j,\, \mathrm{exit}_P(x, j))\bigr).
\]

For products of independent random swaps and fixed permutations, the SauersML bound~\cite[Theorem~2]{SauersML2026} gives the first-power inequality \(\mu \le \prod_{j\in P} p_j\) whenever every pin shares the same allowed exit set, and a common target set likewise underlies the switch argument for unweighted interchange on tori~\cite[Theorem~3.3]{Misaki34D}. Here, however, the allowed exits can depend on the starting pin, and as noted in the two-wire example following~\cite[Theorem~2]{SauersML2026}, the first-power bound then fails: on a single fair switch with \(P = \{0,1\}\) and \(B(j,z) \equiv (z = j)\), both wires return to themselves with probability \(\mu = 1/2 > 1/4 = p_0 p_1\) (checked in \code{scripts/finite_checks.py}). Raising \(\mu\) to the fourth power restores an unconditional product bound for arbitrary feedback wiring and input-dependent exit predicates.

\begin{theorem}[Fourth-power simultaneous exit inequality; \code{Mott.joint_exits}]\label{thm:joint-exits}
For every finite switch circuit satisfying~\eqref{eq:switch-flip}, every pin set \(P \subseteq \alpha\), and every family of exit predicates \(B : P \times \alpha \to \{\mathrm{false}, \mathrm{true}\}\),
\begin{equation}\label{eq:joint-exits}
  \mu^4 \le \prod_{j\in P} p_j.
\end{equation}
\end{theorem}

\begin{proof}
If \(\mu = 0\),~\eqref{eq:joint-exits} is trivial, so assume \(\mu > 0\); then \(p_j \ge \mu > 0\) for all \(j \in P\). For each switch \(i \in \mathcal I\) and realization \(x\), let \(\mathrm{read}_i(x) \subseteq P\) be the set of pins \(j \in P\) whose forward arc from \(j\) to \(\mathrm{exit}_P(x,j)\) passes through \(a_i\) or \(b_i\). Because the arcs originating at distinct pins in \(P\) are vertex-disjoint before hitting \(P\), every switch satisfies three structural properties (\code{Switches.reading}):
\begin{enumerate}
  \item \(\abs{\mathrm{read}_i(x)} \le 2\);
  \item flipping \(x_i\) alone leaves \(\mathrm{read}_i(x)\) unchanged, and leaves both the exit \(\mathrm{exit}_P(x,j)\) and the membership \(j \in \mathrm{read}_k(x)\) invariant for every \(j \notin \mathrm{read}_i(x)\) and every \(k\);
  \item if \(\abs{\mathrm{read}_i(x)} \le 1\), flipping \(x_i\) alone leaves every pin's exit unchanged (by property~(2) every other pin's exit is fixed, so by bijectivity of the exit permutation \(j \mapsto \mathrm{exit}_P(x,j)\) on \(P\) the single remaining pin's exit is fixed as well, whether its arc passes through one or both inputs of switch \(i\)).
\end{enumerate}

Let \(G(x) := \ind{\forall j\in P,\, B(j,\,\mathrm{exit}_P(x,j))}\), so \(\E[G] = \mu\). For any subset of unrevealed switches \(S \subseteq \mathcal I\), denote by \(\E_S[\,\cdot\,](x)\) the conditional expectation averaging over the bits in \(S\) while holding \(\mathcal I \setminus S\) fixed, and write \(M_S(x) := \E_S[G](x)\). Define the conditional likelihood ratio
\[
  r_i^{(S)}(x) := \begin{cases}
    M_S(x) / M_{S\cup\{i\}}(x), & M_{S\cup\{i\}}(x) > 0,\\
    0, & M_{S\cup\{i\}}(x) = 0,
  \end{cases}
\]
which is strictly positive on \(\{G = 1\}\) and satisfies \(\E_{\{i\}}[r_i^{(S)}] \le 1\) everywhere (\code{Coins.density_avg}). Starting from \(S = \mathcal I\) with initial credit functions \(W_j^{(\mathcal I)}(x) := \ind{B(j,\,\mathrm{exit}_P(x,j))}\), reveal switches one by one: when moving from \(S \cup \{i\}\) to \(S\), update each pin's credit by
\[
  W_j^{(S)}(x) := \begin{cases}
    W_j^{(S\cup\{i\})}(x), & j \in \mathrm{read}_i(x),\\
    W_j^{(S\cup\{i\})}(x)\,r_i^{(S)}(x), & j \notin \mathrm{read}_i(x).
  \end{cases}
\]
By property~(2), whenever \(j \notin \mathrm{read}_i(x)\), \(W_j^{(S\cup\{i\})}\) does not depend on bit \(i\), while \(\E_{\{i\}}[r_i^{(S)}] \le 1\); hence \(\E[W_j^{(S)}] \le \E[W_j^{(S\cup\{i\})}] \le p_j\) and \(W_j^{(S)} > 0\) on \(\{G = 1\}\) are preserved at every step (\code{Reading.update_credit}).

Track the information functional (evaluating logarithms only on \(\{G = 1\}\), where \(W_j > 0\) and \(M_S > 0\), with zero summand when \(G = 0\))
\[
  \Phi(S, W) := \E\!\left[G(x)\!\left(\sum_{j\in P}\log W_j(x) - (\abs{P} - 4)\log M_S(x)\right)\right].
\]
At the start \(S = \mathcal I\), \(W_j^{(\mathcal I)} = 1\) whenever \(G = 1\) and \(M_{\mathcal I} \equiv \mu\), so \(\Phi(\mathcal I, W^{(\mathcal I)}) = -(\abs{P} - 4)\mu\log\mu\). At the end \(S = \varnothing\), \(M_\varnothing = G = 1\) on \(\{G=1\}\), giving \(\Phi(\varnothing, W^{(\varnothing)}) = \sum_{j\in P}\E[G\log W_j^{(\varnothing)}]\).

When revealing bit \(i\) from \(S \cup \{i\}\) to \(S\), write \(r_i := r_i^{(S)}\) and \(\mathrm{spare}_i(x) := 2 - \abs{\mathrm{read}_i(x)} \in \{0,1,2\}\). The change in \(\Phi\) simplifies algebraically to
\[
  \Phi(S, W^{(S)}) - \Phi(S\cup\{i\}, W^{(S\cup\{i\})})
  = \E\!\left[G(x)\,\bigl(2 + \mathrm{spare}_i(x)\bigr)\log r_i(x)\right].
\]
By properties~(2) and~(3), the product \(u(x) := \mathrm{spare}_i(x)\,G(x)\) is invariant under flipping bit \(i\) alone (for \(\abs{\mathrm{read}_i} = 2\), \(\mathrm{spare}_i = 0\); for \(\abs{\mathrm{read}_i} \le 1\), both \(\mathrm{spare}_i\) and \(G\) are invariant). Conditioning on \(\mathcal I \setminus S\) and writing \(q_1 = M_S(x)\), \(q_0 = M_{S\cup\{i\}}(x) = \E_{\{i\}}[q_1]\), and \(U_i = \E_S[u](x) \in [0, 2\min(q_1,q_0)]\) (independent of bit \(i\)), the scalar inequality
\[
  \left(2 + \frac{U_i}{q_0}\right)(q_1 - q_0)
  \le (2 q_1 + U_i)\log\frac{q_1}{q_0}
\]
holds for all \(q_0 > 0\), \(q_1 > 0\), and \(0 \le U_i \le 2\min(q_1,q_0)\) (and extends continuously to \(q_1 = 0\), where \(U_i = 0\) and the right-hand side vanishes while the left-hand side is \(-2 q_0 \le 0\), and trivially to \(q_0 = 0\)). Averaging over bit \(i\) kills the left-hand side, proving \(\Phi(S, W^{(S)}) \ge \Phi(S\cup\{i\}, W^{(S\cup\{i\})})\) (\code{Reading.ratio_ineq}, \code{Reading.info_mono}).

Thus \(-(\abs{P}-4)\mu\log\mu \le \sum_{j\in P}\E[G\log W_j^{(\varnothing)}]\). For each \(j \in P\), applying \(\log(y) \le y - 1\) to \(y = W_j^{(\varnothing)} / (p_j/\mu)\) and using \(\E[W_j^{(\varnothing)}] \le p_j\) gives
\[
  \E\bigl[G\log W_j^{(\varnothing)}\bigr]
  \le \E\!\left[G\log\frac{p_j}{\mu} + \frac{\mu}{p_j} W_j^{(\varnothing)} - G\right]
  \le \mu\log\frac{p_j}{\mu}.
\]
Summing over \(j \in P\), dividing by \(\mu > 0\), and cancelling \(\abs{P}\log\mu\) yields \(4\log\mu \le \sum_{j\in P}\log p_j\), i.e.,~\eqref{eq:joint-exits}.
\end{proof}

\begin{corollary}[Pin-avoidance bound; \code{Switches.avoid}]\label{cor:avoid}
Let \(E, T \subseteq \alpha\) be disjoint finite sets and let \(\varepsilon > 0\). If
\[
  \sum_{j\in T} \Prob\bigl(\mathrm{exit}_{T\cup E}(x, j) \in T\bigr) \le \abs{T}\,\varepsilon^4,
\]
then the probability that every cycle touching \(T\) avoids \(E\) is at most \(\varepsilon^{\abs{T}}\).
\end{corollary}

\begin{proof}
Every cycle touching \(T\) avoids \(E\) if and only if \(\mathrm{exit}_{T\cup E}(x,j) \in T\) for every \(j \in T\). Applying Theorem~\ref{thm:joint-exits} to \(P = T \cup E\) with unconstrained predicates on \(E\) gives \(\Prob(\text{avoid } E)^4 \le \prod_{j\in T} p_j\), where \(p_j = \Prob(\mathrm{exit}_{T\cup E}(x,j) \in T)\). Because \(\sum_{j\in T}(p_j/\varepsilon^4 - 1) \le 0\), applying \(y \le \ee^{y-1}\) factor by factor (\code{geom_scale}, valid also for \(T = \varnothing\)) gives \(\prod_{j\in T} (p_j/\varepsilon^4) \le \exp(\sum_{j\in T}(p_j/\varepsilon^4 - 1)) \le 1\), i.e., \(\prod_{j\in T} p_j \le \varepsilon^{4\abs{T}}\); taking fourth roots completes the proof.
\end{proof}

\subsection{One-point flux and dissipation}\label{subsec:flux}

To apply Corollary~\ref{cor:avoid}, we must bound the expected number of returns \(\sum_{j\in T} \Prob(\mathrm{exit}_{T\cup E}(x,j) \in T)\). Say a state \(z \in \alpha\) is \emph{live} (for \(f(x)\) and \(P = T \cup E\)) if its cycle intersects \(P\). Given an adaptive stopping-rule search \(S_{\mathrm{ask}}(x) \subseteq \mathcal I\), define the revealed switch set \(F(x) \subseteq \mathcal I\) to be the union of \(S_{\mathrm{ask}}(x)\) and all switches having at least one input on an unpinned (non-live) cycle (\code{Switches.seen}); thus every free switch \(i \notin F(x)\) has both inputs \(a_i, b_i\) live. Expose the snapshot \(H(x)\) recording the live set \(\mathrm{Live}(f(x), P)\) together with the outcomes \((x_i)_{i\in F(x)}\) (\code{Switches.expose}). On the conditional law \(\Prob(\,\cdot \mid H(y) = H(x))\), define the input and output fluxes \(u(z), v(z) \in [0,1]\) as the conditional probabilities that the backward arc entering \(z\) (respectively, arriving at \(z\) from \(f(y)^{-1}(z)\)) originated in \(T\).

\begin{proposition}[Conditioned harmonic update and squared dissipation; \code{PinFlux}, \code{FluxEnergy}]\label{prop:flux}
Suppose the switch inputs \(\{a_i, b_i\}_{i\in\mathcal I}\) are pairwise disjoint and each switch \(i\) acts as a gate mapping \((a_i, b_i)\) to \((a_i', b_i')\) when \(y_i = 0\) and to \((b_i', a_i')\) when \(y_i = 1\). With \(F(x)\) and \(H(x)\) defined as above (so every \(i \notin F(x)\) has both inputs live):
\begin{enumerate}
  \item For every unrevealed switch \(i \notin F(x)\), letting \(p_i := p_i(1)\),
  \begin{equation}\label{eq:flux-update}
    v(a_i') = u(a_i) - p_i\bigl(u(a_i) - u(b_i)\bigr),
    \qquad
    v(b_i') = u(b_i) + p_i\bigl(u(a_i) - u(b_i)\bigr).
  \end{equation}
  \item Every revealed switch \(i \in F(x)\) and every non-switch wire preserves flux (\(v(f(x)(z)) = u(z)\)), while every non-pin state \(z \notin P\) satisfies \(v(z) = u(z)\) and every pin \(j \in P\) satisfies \(u(j) = \ind{j\in T}\).
  \item Summing the squared-flux drop across the entire circuit yields the exact dissipation identity
  \begin{equation}\label{eq:flux-energy}
    \sum_{i \notin F(x)} 2 p_i (1 - p_i)\bigl(u(a_i) - u(b_i)\bigr)^2
    = \abs{T} - \sum_{j\in P} v(j)^2 \le \abs{T}.
  \end{equation}
  \item From any state \(z\) with \(v(z) > 0\), there exists a pin \(k \in T\) connected to \(z\) by a path of possible switch transitions (without intermediate hits of \(P\)) along which the input flux stays at least \(v(z)\) (\code{Snapshot.high}).
\end{enumerate}
\end{proposition}

\begin{proof}
Let \(c_T(i, y) := \ind{\text{arc at } a_i \text{ starts in } T} - \ind{\text{arc at } b_i \text{ starts in } T}\). For any \(i \notin F(x)\) and \(y\) with \(H(y) = H(x)\), both \(a_i\) and \(b_i\) are live. Whenever \(c_T(i,y) \ne 0\), the two backward arcs ending at \(a_i\) and \(b_i\) therefore originate from \emph{distinct} pins in \(P\) (one in \(T\), one in \(P \setminus T\)); flipping \(y_i\) swaps the continuations of two distinct pinned arcs, preserving \(\mathrm{Live}(f(y), P)\), the revealed outcomes on \(F(x)\), and \(c_T(i,y)\) itself (\code{Snapshot.distinct}, \code{Snapshot.ignores}). Since \(y_i\) is independent of the remaining coins under the unconditional law, \(\E[\ind{y_i = 1} c_T(i,y) \mid H = H(x)] = p_i(u(a_i) - u(b_i))\). Substituting this into the exact identity \(\ind{\text{arc into } a_i' \text{ from } T} = \ind{\text{arc at } a_i \text{ from } T} - \ind{y_i=1} c_T(i,y)\) (and similarly for \(b_i'\)) proves~\eqref{eq:flux-update}, without assuming conditional independence across switches.

Squaring~\eqref{eq:flux-update} gives
\[
  u(a_i)^2 + u(b_i)^2 - v(a_i')^2 - v(b_i')^2 = 2 p_i(1-p_i)\bigl(u(a_i) - u(b_i)\bigr)^2.
\]
Summing \(u(z)^2 - v(f(x)(z))^2\) over all \(z \in \alpha\) and using bijectivity of \(f(x)\) collapses the right-hand side to \(\sum_{z\in\alpha}(u(z)^2 - v(z)^2) = \sum_{j\in P}(u(j)^2 - v(j)^2) = \abs{T} - \sum_{j\in P} v(j)^2\), proving~\eqref{eq:flux-energy}. Finally, let \(A\) be the set of states from which \(z\) is reachable via possible switch transitions avoiding intermediate pins with flux \(\ge v(z)\); \(A\) is nonempty by~\eqref{eq:flux-update}, and choosing \(k_* \in A\) maximizing \(u\) forces its backward arc under \(f(x)\) to remain at the same maximum value \(u(k_*) \ge v(z) > 0\) until reaching its originating pin \(k \in T\) (\code{Snapshot.high}).
\end{proof}

\subsection{Multiscale energy and short-arc suppression}\label{subsec:spatial}

We now connect the circuit dissipation~\eqref{eq:flux-energy} to three-dimensional geometry in order to close Corollary~\ref{cor:avoid} inductively across scales and to suppress short arcs connecting distant boxes.

Divide one compressed turn of the switch circuit into \(J\) horizontal time rows. From each test pin \(z \in T\), run a backward search stopping once it enters the interior of its box or reaches the search cap \(C_{\mathrm{lim}}\) (\code{Survey}). Because stopping-revealed coins are included in \(F(x)\), any early stop leaves behind one surviving high-flux point on each of \(S\) preceding persistence cuts (\code{Current.peak}). Charging the dissipation \(2p_i(1-p_i)(u(a_i)-u(b_i))^2\) of each free switch to its two participating particles and pulling back to row starts assigns each spatial point \(x\) a nonnegative energy density \(e(x)\) with total spatial energy \(\sum_x e(x) \le 2\abs{T}\). Inside locally sound boxes containing few deleted particles, short detours along two-dimensional coordinate planes compare neighboring values of the row-averaged flux.

Organize the three-dimensional grid of boxes into a hierarchy with branching factor \(b\) (so a box of height \(k+1\) contains \(b^3\) child boxes of height \(k\)), in which every accepted parent box loses at most two defective children (obtained by intersecting the binary failure trees for history screening and coin screening). Compare the average flux across two adjacent boxes of height \(k\) whose combined energy is at most \(E_{\mathrm{box}}\): averaging along the \(b^2\) face-orthogonal lines connecting them (using a coarse diameter estimate only on the at most \(4\) lines blocked by the at most \(2\) defective children in each box) bounds the difference of box averages by \(142\sqrt{E_{\mathrm{box}}/b}\). Choosing a spatial growth parameter \(\sigma \ge 2\) with \((142\sigma)^2 \le b\) propagates this estimate across all heights \(0 \le k \le d\): on a good screening realization where the absorbing reservoir \(E_-\) arises from a useful seed with at least half of its leaves retained as zero-valued anchors, let \(U\) be the successful positive-flux subset of an admissible trial \(T\) (having traced boxes, multiscale sparsity with multiplicity at most \(K_{\mathrm{sp}}(\sigma^2/4)^k\) in every height-\(k\) box, and cardinality cap \(\abs{U} \le K_{\mathrm{sp}} 2^{n_*}\)). Comparing \(U\) against the surviving anchors yields (\code{BoxGrid.Sparse.energy}, \code{Atlas.Ground.high})
\begin{equation}\label{eq:sparse-energy}
  S \sum_{j \in U} v_j^2 \le 2 C_{\mathrm{sp}} K_{\mathrm{sp}}\,\abs{T},
\end{equation}
where \(C_{\mathrm{sp}}\) is a dimensionless geometric constant depending only on \((b,\sigma)\) and the local box parameters.

\begin{theorem}[Closed pin-avoidance induction and short-arc suppression; \code{ProbeMean}, \code{Avoidance}, \code{Brief}]\label{thm:pin-brief}
On any realization of the film satisfying the deterministic screening conditions of Section~\ref{sec:assembly}, fix two nested absorbing sets chosen prior to the coins from a useful seed box of height \(n_*\): a sparse reservoir \(E_-\) consisting of all sites and cuts in the leaves of a selected binary tree inside that box (so \(\abs{E_-} \le J H^3 2^{n_*}\), with at least half of its leaves retained as anchors on good realizations), and the full box \(E_+\) of height \(n_*\) (so \(\abs{E_+} \le J H^3 b^{3 n_*}\)).
\begin{enumerate}
  \item \emph{Pin-avoidance induction.} For every admissible test family \(T\) disjoint from \(P \supseteq E_-\) (meaning \(T\) satisfies the trial conditions of \code{Atlas.Trial}: listed cut positions, useful boxes, compatible rows for nearby pins, cardinality cap, and multiscale sparsity),
  \begin{equation}\label{eq:avoid-closed}
    \Prob\bigl(\forall j \in T,\; \text{cycle of } j \text{ avoids } P\bigr) \le \varepsilon^{\abs{T}},
  \end{equation}
  and the expected number of returns of \(T\) to \(T\) before hitting \(E_-\) obeys \(\E[R_T] \le \abs{T}\,\varepsilon^4\).
  \item \emph{Short-arc suppression.} Suppose the radial band parameters \((k, m_*)\) satisfy the admissibility conditions \(k \le n_*\), \(0 < m_* \le 2^{n_*}\), and \(4^k m_* \le \sigma^{2k}\) (\code{Bands}; specialized in Section~\ref{sec:assembly} to \(k = 90 u\), \(m_* = z^{76}\), and \(\delta_{\mathrm{rad}} = z^{-36}\)). For any two initial-cut particles \(i, j\) whose lifted sup-distance exceeds \(4 H b^k (m_* + 1)\) with \(i\) in a clear neighborhood at height \(k\), letting \(\mathrm{shadow}_{t D_*}(E_+)\) be the backward preimage of \(E_+\) within \(t D_*\) compressed steps (where \(D_*\) is the compressed turn length, independent of \(n\)), the event \(\mathrm{Short}_t(i, j)\) that \(j = \sigma_{\mathrm{cut}}^{\ell}(i)\) for some \(0 \le \ell \le t\) (with \(\sigma_{\mathrm{cut}}\) the physical cut permutation) satisfies (\code{Atlas.Season.brief}, \code{Atlas.Season.quick})
  \begin{equation}\label{eq:short-arc}
    \Prob\bigl(\mathrm{Short}_t(i, j)\bigr)
    \le \delta_{\mathrm{rad}} + \mathrm{noise} + \Prob\bigl(i \in \mathrm{shadow}_{t D_*}(E_+)\bigr),
  \end{equation}
  whenever \(\delta_{\mathrm{rad}} \ge 0\) satisfies \(2 C_{\mathrm{sp}} \le m_* \delta_{\mathrm{rad}}^2\), while \(\abs{\mathrm{shadow}_{t D_*}(E_+)} \le (t D_* + 1)\abs{E_+}\) controls the last term after averaging over starting sites.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For~(1), proceed by downward induction on \(\abs{P}\) (strong induction on \(\abs{\mathcal{P}_{\mathrm{ext}} \setminus P}\); \code{Atlas.cutoff_bootstrap}). To prove~\eqref{eq:avoid-closed} at \(P\), enlarge the absorbing set to \(T \cup P\), where the induction hypothesis already applies. Any defect tree of height \(k\) in the coin-screening hierarchy has \(2^k\) leaves; modulo-\(8\) coordinate splitting extracts a spatially separated subset of density at least \(1/512\), to which the enlarged avoidance hypothesis applies. Combining the spatial energy bound~\eqref{eq:sparse-energy} (which bounds the squared average return flux by \(q\) once \(2 C_{\mathrm{sp}} K_{\mathrm{sp}} \le S q^2\)) with the screening failure probability \(\delta\) yields a mean return fraction at most \(\varepsilon^5 + \varepsilon^6 + 9\varepsilon^{15} \le \varepsilon^4\) (\code{Atlas.Trial.returns}). Corollary~\ref{cor:avoid} immediately closes the induction at \(P\).

For~(2), exclude early contact with \(E_+\) by inserting both endpoints and \(E_+\) into the pin set, and inject unit flux at the starting pin (\(\abs{T} = 1\)); let \(h_* \ge 0\) denote the actual terminal arrival flux on a good realization. If \(h_* > 0\), Proposition~\ref{prop:flux}(4) supplies a high-flux path of possible switch transitions connecting the starting site to the distant target, from which \code{Atlas.Fence.trail} extracts an admissible spatial trail crossing outside the radius-\(4 H b^k(m_* + 1)\) neighborhood. A local descent argument across \(55\) concentric shells around \(27\) nearby parent boxes (each losing at most \(2\) children) forces at least \(m_*\) separated high-flux points, giving (\code{Atlas.Ground.radial})
\[
  m_* h_*^2 \le 2 C_{\mathrm{sp}} \le m_* \delta_{\mathrm{rad}}^2
  \implies h_* \le \delta_{\mathrm{rad}},
\]
bounding the short-arc probability outside \(\mathrm{shadow}_{t D_*}(E_+)\) by \(\delta_{\mathrm{rad}} + \mathrm{noise}\) (by \code{Season.brief}). Adding the union-bound term \(\Prob(i \in \mathrm{shadow}_{t D_*}(E_+))\) gives~\eqref{eq:short-arc}, with \(\abs{\mathrm{shadow}_{t D_*}(E_+)} \le (t D_* + 1)\abs{E_+}\) uniform in \(n\).
\end{proof}

\section{Macroscopic Cycles}\label{sec:macroscopic}

Section~\ref{sec:switches} bounds the probability that a sparse set of test particles avoids a sparse absorbing reservoir \(E_-\). To convert avoidance control into a strictly positive lower bound on the global cycle-sharing probability \(P_{2,L}\), we must prove that typical pairs of particles inside the same mesoscopic macrobox \(D\) share a long cycle with strictly positive probability (at least \(1/3\)). We achieve this via commuting local path-insertion swaps at two well-separated length cutoffs, followed by stratified sampling against \(E_-\).

\subsection{Swap drift and physical insertions}\label{subsec:local-swaps}

For any permutation \(f \in S_V\) and threshold \(t \in \Nat\), let \(N_t(f)\) denote the number of distinct cycles of \(f\) of length strictly greater than \(t\) (so \(0 \le N_t(f) \le V/(t+1)\)), and write \(I_t(f, i) := \ind{\abs{\mathrm{orb}(f,i)} > t}\). Let \(f^{(i,j)}\) denote the permutation obtained from \(f\) by transposing the successors of \(i\) and \(j\) (\code{exchangeAt f i j}), and set
\[
  \mathrm{rel}_t(f; i, j) := 2 I_t(f, i)\,\ind{i \sim_f j} - I_t(f, i) I_t(f, j),
\]
where \(i \sim_f j\) means that \(i\) and \(j\) belong to the same cycle of \(f\). Define two boundary events: \(\mathrm{Border}_t(f, i)\) holds when \(t/2 < \abs{\mathrm{orb}(f, i)} \le t\), and \(\mathrm{Short}_t(f, i, j)\) holds when \(j = f^k(i)\) for some \(0 \le k \le t\).

\begin{lemma}[Swap drift of the long-cycle count; \code{relation_error}]\label{lem:balance-rule}
For every \(t \in \Nat\), \(f \in S_V\), and \(i, j \in \{1,\dots,V\}\),
\begin{align}\label{eq:balance-rule}
  \bigl\lvert N_t(f^{(i,j)}) - N_t(f) - \mathrm{rel}_t(f; i, j)\bigr\rvert
  \le 2\Bigl(&\ind{\mathrm{Border}_t(f,i)} + \ind{\mathrm{Border}_t(f,j)} \notag\\
    &+ \ind{\mathrm{Short}_t(f,i,j)} + \ind{\mathrm{Short}_t(f,j,i)}\Bigr).
\end{align}
\end{lemma}

\begin{proof}
If \(i = j\), then \(f^{(i,i)} = f\), so \(N_t(f^{(i,i)}) - N_t(f) = 0\); if \(i \ne j\), then \(f^{(i,j)}\) either merges two distinct cycles of \(f\) or splits one cycle of \(f\) into two, so \(\abs{N_t(f^{(i,j)}) - N_t(f)} \le 1\). In every case \(\abs{N_t(f^{(i,j)}) - N_t(f)} \le 1\) and \(\abs{\mathrm{rel}_t(f; i, j)} \le 1\), so the left-hand side of~\eqref{eq:balance-rule} never exceeds \(2\). Hence~\eqref{eq:balance-rule} holds automatically if any of the four boundary indicators is \(1\). Suppose all four indicators vanish (which forces \(i \ne j\) since \(\mathrm{Short}_t(f,i,i)\) always holds). If \(i \not\sim_f j\), then merging their cycles creates a cycle of length \(\abs{\mathrm{orb}(f,i)} + \abs{\mathrm{orb}(f,j)}\); because neither cycle has length in \((t/2, t]\), the merged cycle is long (\(> t\)) if and only if at least one of the two original cycles was long, giving \(N_t(f^{(i,j)}) - N_t(f) = -I_t(f,i) I_t(f,j) = \mathrm{rel}_t(f;i,j)\). If instead \(i \sim_f j\), the split produces two arcs of lengths strictly exceeding \(t\) (since neither \(\mathrm{Short}_t(f,i,j)\) nor \(\mathrm{Short}_t(f,j,i)\) holds), so \(N_t(f^{(i,j)}) - N_t(f) = +1 = \mathrm{rel}_t(f;i,j)\).
\end{proof}

To implement the transposition \(f \mapsto f^{(i,j)}\) directly on the physical discrete-time Bose--Hubbard law without assuming independence across macroboxes, we expose an initial opening window of \(T_{\mathrm{open}} = A c_*\) microsteps (fitting within the total microstep count of the period) inside each of \(N_{\mathrm{box}}\) pairwise disjoint macroboxes \(\{D_\iota\}_{\iota}\) (\code{actual_tips}). Inside macrobox \(D_\iota\), select two sites \(x_\iota, y_\iota\) connected by a path of length at most \(A\) within \(D_\iota\). Call a configuration \emph{active} at \(\iota\) (\(\mathrm{Active}_\iota\)) when \(x_\iota \ne y_\iota\) and both sites are singly occupied at the initial cut (when \(x_\iota = y_\iota\) the transposition acts identically; \code{BalanceRule}). Whenever \(\mathrm{Active}_\iota\) holds, both particles remain stationary throughout the \(T_{\mathrm{open}}\) opening microsteps, and the time-integrated occupancy load in \(D_\iota\) during the opening window is at most \(1\), we consider the \emph{normalized menu} of all region-constrained endpoint-exchanging tracks of \(A c_*\) microsteps inside \(D_\iota\) while right-multiplying the cut permutation by their transposition (the subfamily of short time-slotted bidirectional paths of length at most \(A\) across the \(c_*\) slots per step provides the normalization lower bound). Averaging over this normalized menu of microscopic path-dependent involutions induces a single deterministic involution \(\Phi_\iota\) on the pair \((u_{\mathrm{init}}, \sigma)\) of initial occupation and cut permutation (\code{Parcel.gate}, \code{Device.operations}).

\begin{proposition}[Commuting local swap operators and cross-covariance]\label{prop:ops}
Under the opening-window conditions above, with \(r > 0\), \(c_* > 0\), \(\abs{h} \le 3/8\), \(c_* \delta r \le 1\), and \(\delta T_{\mathrm{open}}\abs{D_\iota} \le 1\) (\code{PhysicalExchange}, \code{Transfer}):
\begin{enumerate}
  \item Each normalized macrobox track-insertion menu induces an involutive cut-pair map \(\Phi_\iota\) on \((u_{\mathrm{init}}, \sigma)\) with input indicator \(a_\iota \in \{0,1\}\) (requiring \(\mathrm{Active}_\iota\), quietness, and load \(\le 1\)) and Radon--Nikodym distortion \(b_\iota\) bounded by
  \begin{equation}\label{eq:rn-bound}
    \abs{b_\iota} \le H_* := \frac{\ee^6}{(c_* \delta r)^{2 A}},
  \end{equation}
  and the induced maps \(\Phi_\iota, \Phi_{\iota'}\) on disjoint macroboxes commute (\code{Parcel.operations}).
  \item For any observables \(N\) and bounded box weights \(\{W_\iota\}\) (with \(\abs{W_\iota} \le M_W\)) depending on the cut pair \(\xi = (u_{\mathrm{init}}, \sigma)\), setting \(Y_\iota(\omega) := b_\iota(\omega) W_\iota(\Phi_\iota(\xi(\omega))) - a_\iota(\omega) W_\iota(\xi(\omega))\) yields the exact drift and off-diagonal covariance identities (\code{Operations.paired}, \code{Operations.cross}):
  \begin{align}
    \E\bigl[N(\xi) Y_\iota\bigr]
      &= \E\bigl[a_\iota W_\iota(\xi)\bigl(N(\Phi_\iota(\xi)) - N(\xi)\bigr)\bigr],
      \label{eq:paired}\\
    \E\bigl[Y_\iota Y_{\iota'}\bigr]
      &= \E\Bigl[a_\iota a_{\iota'}\bigl(W_\iota(\Phi_{\iota'}(\xi)) - W_\iota(\xi)\bigr)
          \bigl(W_{\iota'}(\Phi_\iota(\xi)) - W_{\iota'}(\xi)\bigr)\Bigr]
      \qquad (\iota \ne \iota').
      \label{eq:cross}
  \end{align}
\end{enumerate}
\end{proposition}

\begin{proof}
Each track in the short time-slotted subfamily replaces at most \(2 A\) stay steps by nearest-neighbor hops of weight \(\delta r\), so summing over the full menu yields a normalization of at least \((c_* \delta r)^{2A}\); any track in the menu perturbs the diagonal potential action over the opening window by at most \(6\) whenever the macrobox load is at most \(1\), \(\abs{h} \le 3/8\), and \(\delta T_{\mathrm{open}}\abs{D_\iota} \le 1\). Dividing by the menu normalization produces \(\abs{b_\iota} \le \ee^6/(c_* \delta r)^{2A}\), and disjointness of macroboxes guarantees exact commutation of the insertions, input indicators, and Radon--Nikodym factors. Identity~\eqref{eq:paired} follows immediately from the transfer law \(\E[b_\iota F(\xi)] = \E[a_\iota F(\Phi_\iota(\xi))]\) applied to \(F(\xi) = W_\iota(\Phi_\iota(\xi)) N(\xi)\). Expanding \(Y_\iota Y_{\iota'}\) into four terms and applying the single- and double-box transfer laws together with \(\Phi_\iota \circ \Phi_{\iota'} = \Phi_{\iota'} \circ \Phi_\iota\) and \(\Phi_\iota^2 = \mathrm{id}\) collapses the expectation into~\eqref{eq:cross}.
\end{proof}

Applying Cauchy--Schwarz to \(\E[N_t \sum_\iota Y_\iota]\) using~\eqref{eq:paired},~\eqref{eq:cross}, and \(0 \le N_t \le V/(t+1)\), and controlling the missing active-input probability \(\mathbf 1_{\mathrm{Active}_\iota} - a_\iota\) (failure of quietness or load bounds on active pairs) via exponential hop moments (\code{hops_mean}, \code{Ineligible}), gives the weighted drift bound (\code{MeshLaw.swap_drift}): if each single swap \(\Phi_\iota\) alters at most \(m'\) other box weights \(W_{\iota'}\), then the variance of \(\sum_\iota Y_\iota\) scales only as \(N_{\mathrm{box}}(H_*^2 + m') M_W^2\), driving the average drift of \(N_t\) to zero once \(N_{\mathrm{box}} \gg (V/(t+1))^2(H_*^2 + m') M_W^2\) and the missing active-input error is small.

\subsection{Two-cutoff local balance}\label{subsec:two-cut}

For sub-boxes \(A, B'\) inside a macrobox \(D\), let \(\rho_t(A)\) be the fraction of sites in \(A\) that are singly occupied at the initial cut and lie on a cycle longer than \(t\), and let \(C_t(A, B')\) be the probability that two independent uniform sites in \(A \times B'\) are both singly occupied, lie on cycles longer than \(t\), and belong to the same cycle.

Choose two well-separated length cutoffs \(t_1 \ge t_2 > 0\) from disjoint candidate bands (each band family containing \(W_b\) dyadic intervals) so that the expected fraction of particles lying in the border band \((t_\nu/2, t_\nu]\) is at most \(1/W_b\) (\code{threshold}). Apply Proposition~\ref{prop:ops} in two ways across pairs of neighboring sub-boxes inside each macrobox:
\begin{enumerate}
  \item \emph{Unweighted balance} (\(W_\iota \equiv 1\), \(M_W = 1\), \(m' = 0\)) at both \(t = t_1\) and \(t = t_2\): Lemma~\ref{lem:balance-rule} and~\eqref{eq:paired} show that \(\abs{\E[2 C_t(A, A) - \rho_t(A)^2]} \le \eta\) (\code{Bench.Good.plain}).
  \item \emph{Normalized balance} at \(t = t_1\) with weights \(W_\iota = (d_A d_{B'})^{-1}\), where \(d_A := \max\{\rho_{t_2}(A), 1/z\}\) for a large truncation parameter \(z \ge 1\): here \(M_W = z^2\), and because a single transposition can move a particle into or out of a cycle of length \(> t_2\) only for at most \(2 t_2\) particles (changing at most \(m' \le 2 t_2\) sub-box weights across the torus),~\eqref{eq:cross} remains tightly controlled (\code{Bench.Good.scaled}), yielding
  \[
    \left\lvert \E\!\left[\frac{2 C_{t_1}(A, B') - \rho_{t_1}(A)\rho_{t_1}(B')}{d_A d_{B'}}\right] \right\rvert \le \eta
  \]
  for every adjacent sub-box pair \((A, B')\) (including \(A = B'\)).
\end{enumerate}

Write \(\mathrm{gap}_t(A, B') := 2 C_t(A, B') - \rho_t(A)\rho_t(B')\), and let \(\mathrm{early}_t(A, B')\) be the averaged short-arc indicator for uniform pairs in \(A \times B'\) (both singly occupied and connected within \(t\) forward steps). Under the uniform average over macroboxes \(D\) and the centered discrete-time physical law, screening, shadow control, and Theorem~\ref{thm:pin-brief}(1)--(2) bound the two border-band margins, both directional short-arc errors \(\E[\mathrm{early}_{t_1}(A, B')]\), and the low-density probability \(\Prob(\rho_{t_1}(A) < 1/z)\) each by a smaller tolerance \(\xi\) (in Section~\ref{sec:assembly}, \(d_x = \xi = z^{-30}\)), where \(d_x\) is the swap-drift error budget. Because normalization by \((d_A d_{B'})^{-1} \le z^2\) amplifies the four boundary errors of Lemma~\ref{lem:balance-rule} by \(z^2\), requiring \(2 d_x + 8 z^2 \xi \le \eta\) (\code{Comparison.fits}, \code{ScaleValues}) produces both the unweighted balance \(\abs{\E[\mathrm{gap}_{t_\nu}(A, A)]} \le \eta\) (\(\nu = 1, 2\)) and the normalized balance \(\abs{\E[\mathrm{gap}_{t_1}(A, B')/(d_A d_{B'})]} \le \eta\) for adjacent pairs \((A, B')\), alongside \(\E[\mathrm{early}_{t_1}(A, A)] \le \eta\) and \(\Prob(\rho_{t_1}(A) < 1/z) \le \eta\) (\code{Settled}).

Because \(C_{t_2}(A,A) - C_{t_1}(A,A) \le \mathrm{early}_{t_1}(A,A)\), algebraic expansion yields the pointwise inequality (\code{Tip.two_levels})
\[
  \bigl(\rho_{t_2}(A) - \rho_{t_1}(A)\bigr)^2
  \le 2\,\mathrm{early}_{t_1}(A, A) + \mathrm{gap}_{t_1}(A, A) - \mathrm{gap}_{t_2}(A, A),
\]
whose expectation is therefore at most \(4\eta\) (\code{Settled.levels}). Combined with \(\Prob(\rho_{t_1}(A) < 1/z) \le \eta\), this bounds \(\E[(1 - \rho_{t_1}(A)/d_A)^2] \le 5 z^2 \eta\) (\code{Settled.normalized}). Next, for each sub-box \(A\) and realization, form the normalized per-cycle vector \(v_A\) indexed directly by subsets of labels \(\cC \subseteq \{1,\dots,V\}\) (avoiding any global cycle numbering across realizations), with component \(v_A(\cC) := \rho_{t_1}(A;\cC)/d_A\) representing the normalized fraction of sites in \(A\) belonging to long cycle \(\cC\). Then \(\langle v_A, v_{B'}\rangle = C_{t_1}(A, B')/(d_A d_{B'})\). Expanding \(\E[\norm{v_A - v_{B'}}^2]\) via the normalized balance identities yields (\code{Settled.adjacent})
\[
  \bigl\lvert \E[\langle v_A, v_C\rangle] - \E[\langle v_{B'}, v_C\rangle]\bigr\rvert \le \alpha
  \qquad\text{whenever } \alpha \ge 0 \text{ and } 12 z^2 \eta \le \alpha^2.
\]
Walking along coordinate paths across a macrobox \(D\) of \(G_{\mathrm{sub}}\) sub-boxes per side (at most \(3 G_{\mathrm{sub}}\) steps) and averaging over all sub-box pairs \((A, B')\) in \(D \times D\) recovers a macroscopic lower bound on same-cycle collisions.

\begin{proposition}[Macrobox same-cycle lower bound; \code{large_mass}]\label{prop:macrobox}
Suppose the swap-drift, margin, directional short-arc, and low-density bounds hold with \(2 d_x + 8 z^2 \xi \le \eta\) under the uniform average over macroboxes \(D\) and the centered discrete-time physical law, together with \(G_{\mathrm{sub}} \ge 3\), \(\alpha \ge 0\), \(12 z^2 \eta \le \alpha^2\), \(\eta/2 + 16 G_{\mathrm{sub}}\alpha \le 1/16\), and expected scarcity \(\E[1 - \rho_{t_1}(D)] \le 1/32\). Then
\begin{equation}\label{eq:macrobox-third}
  \E\bigl[C_{t_1}(D, D)\bigr]
  \ge \frac{1}{2} - \frac{\eta}{2} - 16 G_{\mathrm{sub}}\alpha - 3\,\E\bigl[1 - \rho_{t_1}(D)\bigr]
  \ge \frac{1}{3}.
\end{equation}
\end{proposition}

To verify the scarcity and short-arc hypotheses of Proposition~\ref{prop:macrobox} under the canonical projection, the grand-to-canonical factor \(C\sqrt{V}\) from Theorem~\ref{thm:projection} is paid only \emph{once} via an exponential moment over all subsets of failed boxes (\code{MeshLaw.fraction}), keeping the expected fraction of screened-out boxes exponentially small rather than multiplying it by \(\sqrt{V}\).

\subsection{Sparse reservoir extraction}\label{subsec:reservoir}

We now lift the local lower bound~\eqref{eq:macrobox-third} inside a macrobox \(D\) to the global largest-cycle fraction \(\E[\lmax]\) and hence to \(P_{2,L}\) (Figure~\ref{fig:proof-arch}(b)).

Partition each macrobox \(D\) into \(M_s = 2^{n_*}\) congruent sub-blocks, and select one site from each sub-block using a \emph{single common uniform offset} across all \(M_s\) sub-blocks. Let \(T\) be the subset of these \(M_s\) sampled sites that are singly occupied, pass local screening, and lie \emph{outside} the leaves of the absorbing reservoir \(E_-\) (ensuring \(T \cap E_- = \varnothing\); sites falling inside the reservoir leaves are removed and charged to the discarded-site fraction \(\mathrm{disc}\)). Because the sub-blocks form a regular grid inside \(D\), the retained set \(T\) is \emph{deterministically} multiscale-sparse at every height \(k\) (\code{BoxGrid.sparse_strata}), satisfying the trial admissibility conditions of Theorem~\ref{thm:pin-brief}(1) with no extra bad-sample event. Simultaneously, by Jensen's inequality applied to the partition into congruent offset classes, the expected number of same-cycle pairs in \(T \times T\) is bounded below by \(M_s^2\,\E[C_{t_1}(D,D)]\) minus the discarded-site error (\code{Tip.cross_mix}).

\begin{theorem}[Reservoir counting and global pair lower bound; \code{reservoir_count}, \code{Panel.gain}]\label{thm:reservoir}
Let \(E_-\) be the sparse absorbing reservoir of Theorem~\ref{thm:pin-brief} (cardinality \(\abs{E_-} \le J H^3 M_s\)), and let \(R_T\) count pins in \(T\) whose first strictly positive hit of \(T \cup E_-\) lies in \(T\).
\begin{enumerate}
  \item Pointwise on every permutation \(f\),
  \begin{equation}\label{eq:reservoir-count}
    \sum_{i, j \in T} \ind{i \sim_f j}
    \le M_s R_T + \sum_{e \in E_-} \sum_{j \in T} \ind{e \sim_f j}.
  \end{equation}
  \item Suppose the macrobox covering covers a fraction at least \(1/c_{\mathrm{cov}}\) of the torus volume injectively, Proposition~\ref{prop:macrobox} holds, and the combined return and discarded-site errors satisfy \(\varepsilon^4 + 2\,\mathrm{disc} \le 1/8\). Then under the centered discrete-time physical law at mesh \(n\),
  \begin{equation}\label{eq:panel-gain}
    a_0^2 \le \bigl(\E[\lmax]\bigr)^2 \le P_{2,L}^{(n)} + \frac{1}{L^3},
    \qquad
    a_0 := \frac{1}{8 c_{\mathrm{cov}} J H^3} > 0.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), fix any \(i \in T\) and split \(j \in T\) into two disjoint sets: \(R = \{j \in T : \mathrm{exit}_{T\cup E_-}(f, j) \in T\}\) (of size \(R_T\)) and \(B = T \setminus R\). Every \(j \in B\) satisfies \(\mathrm{exit}_{T\cup E_-}(f, j) \in E_-\), and since \(f\) is a bijection, the exit map \(j \mapsto \mathrm{exit}_{T\cup E_-}(f, j)\) is injective on \(T\) and preserves cycle membership. Hence \(\sum_{j\in B}\ind{i \sim_f j} \le \sum_{e\in E_-}\ind{i \sim_f e}\), while \(\sum_{j\in R}\ind{i \sim_f j} \le R_T\). Summing over \(i \in T\) (using \(\abs{T} \le M_s\)) yields~\eqref{eq:reservoir-count}.

For~(2), take expectations over the random macrobox and common offset, and then over the physical routing measure. By Theorem~\ref{thm:pin-brief}(1), \(\E[R_T] \le M_s \varepsilon^4\). Because the macrobox covering is injective and covers volume at least \(V / c_{\mathrm{cov}}\), every labelled particle \(k \in \{1,\dots,V\}\) on the initial cut \(\operatorname{im}(\mathrm{sectionAt}(0,0))\) enters the sampled set \(T \subseteq \operatorname{im}(\mathrm{sectionAt}(0,0))\) with marginal probability at most \(c_{\mathrm{cov}} M_s / V\). Because \(\sigma\) is the first-return permutation of \(f\) on the initial cut, the intersection of any extended-port cycle \(\cC_f(e)\) with the initial cut has cardinality \(\abs{\cC_f(e) \cap \operatorname{im}(\mathrm{sectionAt}(0,0))} \le V \lmax(\sigma)\); consequently, each fixed \(e \in E_-\) meets \(T\) in at most \((c_{\mathrm{cov}} M_s / V)\abs{\cC_f(e) \cap \operatorname{im}(\mathrm{sectionAt}(0,0))} \le c_{\mathrm{cov}} M_s \lmax(\sigma)\) points in expectation over the offset and macrobox (\code{Atlas.Panel.meetings_le}). Summing over \(\abs{E_-} \le J H^3 M_s\) and dividing~\eqref{eq:reservoir-count} by \(M_s^2\) gives
\[
  \frac{1}{3} \le \E\bigl[C_{t_1}(D,D)\bigr]
  \le \varepsilon^4 + 2\,\mathrm{disc} + c_{\mathrm{cov}} J H^3\,\E[\lmax]
  \le \frac{1}{8} + c_{\mathrm{cov}} J H^3\,\E[\lmax].
\]
Since \(1/3 - 1/8 = 5/24 > 1/8\), this gives \(\E[\lmax] \ge 1/(8 c_{\mathrm{cov}} J H^3) = a_0\). Applying Proposition~\ref{prop:ensemble}(1) (\code{largest_pair}) at \(N = V = L^3\) yields \(a_0^2 \le (\E[\lmax])^2 \le P_{2,L}^{(n)} + 1/L^3\).
\end{proof}

\section{Proof of \texorpdfstring{Theorem~\ref{thm:main}}{Theorem 1.1}}\label{sec:assembly}

All estimates across Sections~\ref{sec:charge}--\ref{sec:macroscopic} close simultaneously when the parameters are chosen in a strict dependency hierarchy, with no tuning of physical couplings to any subsequence of side lengths.

\subsection{Parameter schedule}\label{subsec:schedule}

We choose the constants in five consecutive stages (summarized in Table~\ref{tab:schedule}):
\begin{enumerate}
  \item \emph{Dimensionless spatial branching (\code{Atlas.radix_exists}).} Fix \(g = 4096\), branching factor \(b = 2^g\), and spatial growth parameter \(\sigma = 2^{2040}\), which satisfy \(g \ge 4096\), \(\sigma^2 \ge 8\), and \((142\sigma)^2 \le b = 2^{16}\sigma^2\).
  \item \emph{Fixed superexchange time \(s \ge s_0\) (\code{Schedule.scale_time}, \code{Schedule.sizing}).} Choose a threshold \(s_0 \ge 2048\) large enough that every real \(s \ge s_0\) is bracketed as \(Z_0^{100000} \le s \le Z_0^{100001}\) for some integer \(\tau\) and \(Z_0 := 2^\tau\) meeting all local clock and spatial inequalities of \code{Schedule.Sizing}. Set the local box side \(H = Z_0^{100010 g}\), avoidance parameter \(\varepsilon = 1/Z_0\), backward search cap \(C_{\mathrm{lim}} = Z_0^{66000}\), persistence cut count \(S = Z_0^{16}\), row duration \(R = \tau^{20}\), row count \(J = \lceil s/R\rceil\), total block count \(Q = J R \in [s, 2s]\), and window-screening exponent \(q_0 = 8194 \tau\). Notice that \(H\), \(J\), and \(c_{\mathrm{cov}} = (6b)^3\) depend \emph{only} on \(s\) (and not on \(r\), \(L\), or \(n\)).
  \item \emph{Weak-hopping radius \(r_0(s)\).} Applying the timing-interval construction (\code{timing_interval}, \code{ClockOutlook}) to \((s, q_0, (3H)^3, Q)\) yields a single positive radius \(r_0(s) > 0\) such that for every fixed \(0 < r \le r_0(s)\), the period \(B = s/(2 r^2)\) partitions into \(m+1 = Q(b_{\mathrm{blk}} + 2 d_{\mathrm{cut}})\) layers of width \(w \in [512, 1024]\) on which both Proposition~\ref{prop:large-charge} (charge decay) and the simultaneous window screening~\eqref{eq:simultaneous-fail} hold. This fixes the compressed turn length \(D_* = Q b_{\mathrm{blk}}\) independently of \(L\) and \(n\).
  \item \emph{All sufficiently large integers \(L\) (\code{Brackets}, \code{Quality}).} For every sufficiently large integer \(L\), pick \(u \in \Nat\) and \(z := b^u\) satisfying \(2^{z^{208}} \le L\) and \(L^{12} \le 2^{z^{210}}\), and choose the top hierarchy depth \(d\) so that \(6 H b^d \le L \le 6 b H b^d\), which provides an injective macrobox covering with fixed covering constant \(c_{\mathrm{cov}} = (6b)^3\). Assign the macrobox, sub-box, stratum, and radial-search heights to \(212 u\), \(204 u\), \(142 u\), and \(90 u\), respectively, with radial shell count \(m_* = z^{76}\) and tolerance \(\delta_{\mathrm{rad}} = z^{-36}\) (satisfying \code{Bands} and \(2 C_{\mathrm{sp}} \le m_* \delta_{\mathrm{rad}}^2\) in Theorem~\ref{thm:pin-brief}(2)); then \(G_{\mathrm{sub}} = b^{8u} = z^8\), \(n_* = 210 g u\), \(M_s = (z^{70})^3 = 2^{n_*}\), \(\eta = z^{-24}\), and \(\alpha = z^{-10}\), verifying \(12 z^2 \eta \le \alpha^2\) and \(\eta/2 + 16 G_{\mathrm{sub}}\alpha \le 1/16\) in Proposition~\ref{prop:macrobox}.
  \item \emph{Fixed-volume microstep refinement (\code{InsertionTime}, \code{ChooseCuts}, \code{ScaleValues}).} At each fixed large \(L\), for every microstep count \(n\) sufficiently large that \(\delta = w/(n+1) \le z^{-1024}\), set \(c_* = \lceil z^{-1024}/\delta\rceil\) and \(A = 6 H z^{204}\); then \(c_*\delta \asymp z^{-1024}\) is bounded away from \(0\) uniformly in \(n\), bounding the Radon--Nikodym distortion~\eqref{eq:rn-bound} by \(H_* \le X := 2^{z^{206}}\) independently of \(n\). Selecting \(t_1, t_2\) from \(W_b = z^{60}\) candidate bands with \(V/t_1 \le 2^{z^{71}}\), \(2^{z^{160}} \le V/t_2 \le X\), and \(t_1/V \le 2^{-z^{70}}\) ensures that the macrobox count \(N_{\mathrm{box}} \ge X^8\) absorbs both \(H_*\) and the scaled cross-term \((V/t_1)^2 t_2 / N_{\mathrm{box}}\), verifying all hypotheses of Theorem~\ref{thm:reservoir} uniformly for all sufficiently large \(n\).
\end{enumerate}

\begin{table}[htbp]
\centering\footnotesize
\caption{Strict dependency hierarchy of the proof parameters in Section~\ref{subsec:schedule}. Each row depends only on choices made in earlier rows.}
\label{tab:schedule}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Stage & Fixed quantities & Role and key relations\\
\midrule
1. Branching & \(g = 4096,\; b = 2^g,\; \sigma = 2^{2040}\) & \((142\sigma)^2 \le b = 2^{16}\sigma^2\); covering constant \(c_{\mathrm{cov}} = (6b)^3\)\\
2. Exchange time & \(s \ge s_0,\; Z_0 = 2^\tau,\; H, J, \varepsilon, q_0\) & \(Z_0^{100000} \le s \le Z_0^{100001}\); \(a_0 = (8 c_{\mathrm{cov}} J H^3)^{-1} > 0\)\\
3. Hopping ratio & \(0 < r \le r_0(s),\; w \in [512,1024],\; D_*\) & \(B = s/(2r^2) = (m+1)w\); simultaneous charge decay and window screening\\
4. Torus side & All large \(L \in \Nat,\; z = b^u,\; d\) & \(2^{z^{208}} \le L,\; L^{12} \le 2^{z^{210}}\); \(G_{\mathrm{sub}} = z^8,\; M_s = 2^{n_*},\; \eta = z^{-24},\; \alpha = z^{-10}\)\\
5. Time mesh & All large \(n \in \Nat\) (\(\delta \le z^{-1024}\)) & \(c_* = \lceil z^{-1024}/\delta\rceil\), \(H_* \le X = 2^{z^{206}}\), \(N_{\mathrm{box}} \ge X^8\), \(W_b = z^{60}\)\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Order of limits and completion}\label{subsec:proof-main}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First set \(U = 1\), so \(B = s/(2 r^2)\). Fix \(s_0 > 0\) from Stage~2 above, let \(s \ge s_0\), fix \(r_0(s) > 0\) from Stage~3, and take any \(0 < r \le r_0(s)\). Because \(r \le r_0(s)\) places \(B = (m+1)w\) with \(512 \le w \le 1024\) and \(r \le \rmax(w)\), the proof of Theorem~\ref{thm:charge} immediately establishes parts~(1) and~(2) of Theorem~\ref{thm:main} (with volume-independent constants \(C, c, B_0 > 0\) valid for all integers \(L \ge 3\)).

For part~(3), fix any integer \(L\) sufficiently large for Stage~4, set local capacity \(K = V = L^3\), and let \(n\) be sufficiently large for Stage~5. Theorem~\ref{thm:reservoir}(2) yields
\[
  a_0^2 \le P_{2,L}^{(n)}(h) + \frac{1}{L^3},
\]
where \(a_0 = 1/(8 c_{\mathrm{cov}} J H^3) > 0\) depends only on \(s\) and \(P_{2,L}^{(n)}(h)\) is the discrete-time pair expectation at centering shift \(h\). By~\eqref{eq:pot-shift}, the factor \(\ee^{B h(p - V)}\) equals \(1\) identically on the canonical sector \(p = V\), so \(P_{2,L}^{(n)}(h) = P_{2,L}^{(n)}(0)\) (\code{MeshLaw.center_pair}). Holding \(L\) fixed and sending the microstep count \(n \to \infty\), Theorem~\ref{thm:mesh}(4) (\code{mesh_pair_lower}) gives
\begin{equation}\label{eq:fixed-L-lower}
  a_0^2 \le P_{2,L} + \frac{1}{L^3}.
\end{equation}
Since~\eqref{eq:fixed-L-lower} holds for every sufficiently large integer \(L\), choosing \(L_1\) so that \(1/L^3 < a_0^2/2\) for all \(L \ge L_1\) yields \(P_{2,L} \ge a_0^2/2\) for every integer \(L \ge L_1\). Taking the limit inferior over all integers \(L \to \infty\) gives
\[
  \liminf_{L\to\infty} P_{2,L} \ge \frac{a_0^2}{2} > 0,
\]
as assembled in \code{positive_pair_limit}, \code{Schedule.complete}, and \code{Mott.separation3D}. Together with \code{ChargeAt.uniform} (\code{Mott.one_body_bound}), this proves Theorem~\ref{thm:main} at \(U = 1\).

Finally, for arbitrary physical repulsion \(U > 0\), set \(t = U r\) and \(\beta = s/(2 U r^2)\). Then \(\beta \Hphys = (\beta U) H = B H\) and \(\beta \Hphys^{(i)}(\varphi) = B H_i(\varphi)\) with \(B = s/(2 r^2)\). Hence \(Z_L\), \(G_L(x,y)\), \(\norm{G_L}\), \(p_L(\sigma)\), \(P_{2,L}\), and \(W_{2,i}\) are unchanged, while the physical twisted free energy and stiffness satisfy \(F_{\mathrm{phys},i,L}(\varphi) = U F_{i,L}(\varphi)\) and \(\Upsilon_{i,L} = U \cdot (L^2 W_{2,i}/(B V)) = (L^2/V) F_{\mathrm{phys},i,L}''(0)\). Replacing \(C\) by \(\max(1,U)C\) preserves both bounds in~\eqref{eq:main-charge} with the exact same constants \(s_0\), \(r_0(s)\), \(c\), and \(B_0\) (\code{UnitsCheck.physical_units_separation}).
\end{proof}

\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:main} settles the conceptual relationship between Feynman permutation cycles, off-diagonal long-range order, and equilibrium superfluidity in the standard three-dimensional unit-filling Bose--Hubbard model. In the exact same canonical Gibbs state at fixed physical parameters \((t, U, \beta)\), macroscopic real-particle permutation cycles (\(\liminf_{L\to\infty} P_{2,L} > 0\), implying mean tagged cycle length \(\E[\mathrm{tag}] = \Omega(L^3)\)) coexist with exponentially decaying single-particle correlations (\(\abs{G_L(x,y)} \le C\ee^{-c\,\dist(x,y)}\)), a uniformly bounded one-body operator norm (\(\norm{G_L}/L^3 \to 0\), excluding Bose--Einstein condensation), and exponentially small equilibrium superfluid stiffness (\(0 \le \Upsilon_{i,L} \le C\ee^{-c L}\)).

From a theoretical-physics standpoint, this coexistence sharpens two points:
\begin{enumerate}
  \item \emph{Exchange without charge transport.} In the ideal Bose gas~\cite{Suto1993,Suto2002}, permutation cycles and BEC are locked together because free particles cannot exchange labels without propagating coherently across space. Strong on-site repulsion \(U \gg t\) breaks this lock: virtual single-particle propagation and global winding pass through intermediate charge-excited states of energy \(O(U)\), so successive hopping factors and spacetime activity suppress both \(G_L(x,y)\) and \(\Upsilon_{i,L}\) exponentially with distance and torus size. By contrast, virtual two-hop superexchange swaps particle labels across neighboring sites with leading swap rate \(\sim 2 t^2/U\) per undirected bond and zero net charge transfer; in three dimensions, these neutral swaps percolate once \(s = 2\beta t^2/U \ge s_0\), forming macroscopic cycles in a charge-localized Mott regime.
  \item \emph{Total winding versus exchange observables.} Since \(W_i \in \Z\) and \(\Upsilon_{i,L} = (L^2/(\beta V))\E[W_i^2] \le C\ee^{-cL}\), Markov's inequality yields
  \[
    \Prob(W_i \ne 0) \le \E[W_i^2] \le \beta C L \ee^{-c L},
  \]
  so nonzero total winding becomes exponentially rare in \(L\) while macroscopic cycles persist. In optical-lattice realizations of the Bose--Hubbard Mott insulator~\cite{Greiner2002}, charge-transport probes couple to \(W_i\) and \(G_L\) and thus see an insulating response; by contrast, while two-component spin dynamics directly probe local superexchange~\cite{Trotzky2008}, inferring the single-component cycle statistic \(P_{2,L}\) from an experimental observable would require a separate argument.
\end{enumerate}

Several natural mathematical and physical questions lie outside the thirteen verified theorems of this paper:
\begin{enumerate}
  \item \emph{Cycle-winding cancellation and ranked cycle laws.} Our proof bounds \(\E[W_i^2]\) directly via real displacement tilting without decomposing \(W_i\) into individual cycle windings; determining individual cycle-winding laws and their counterflow cancellation, as well as proving existence of the thermodynamic limit \(\lim_{L\to\infty} P_{2,L}\), remain open. A further question is whether the ranked macroscopic cycle lengths, normalized by their total mass, follow the Poisson--Dirichlet law \(\mathrm{PD}(1)\): for random interchange, this distribution is proved on the complete graph above the transition~\cite{Schramm2005} and supported numerically in three dimensions~\cite{Barp2015}, while Ioffe and T\'oth~\cite[Sec.~1.6, Conjecture~2]{Ioffe2020} formulate the fixed-time prediction for stirring started from the identity in contrast to their split-and-merge theorem for stationary stirring.
  \item \emph{Sharp phase boundaries and critical scaling.} Theorem~\ref{thm:main} proves existence of a non-optimized threshold \(s_0 > 0\) and weak-hopping radius \(r_0(s) > 0\). Determining the true cycle-percolation boundary \(s_c(r)\) inside the three-dimensional Mott lobe, comparing it quantitatively with the zero-temperature superfluid--Mott transition at \(U_c/t \approx 29.34\)~\cite{Capogrosso2007}, and characterizing the critical exponents of the thermal cycle transition inside the Mott phase are open challenges.
  \item \emph{Additional thermodynamic and dynamical responses.} Here ``Mott'' denotes the strong-coupling unit-filling regime with exponentially decaying \(G_L\) and \(\Upsilon_{i,L}\). Extending the formal analysis to prove a zero-temperature spectral gap, positive-temperature compressibility bounds, or optical Drude weights lies beyond the present work.
  \item \emph{Lower dimensions and non-integer fillings.} In two dimensions, fixed-time unweighted random interchange on the square lattice and square tori has no infinite or macroscopic cycles~\cite{Misaki2D}, suggesting that neutral two-hop superexchange alone should not generate macroscopic cycles deep in the two-dimensional Bose--Hubbard Mott insulator at fixed \(s\); proving this absence rigorously, and analyzing higher integer fillings \(N = \nu V\) (\(\nu \ge 2\)) or non-integer fillings, are natural directions for future work.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All thirteen public theorems underlying Theorems~\ref{thm:main}, \ref{thm:charge}, \ref{thm:response}, \ref{thm:mesh}, \ref{thm:activity}, \ref{thm:projection}, and \ref{thm:joint-exits} and Propositions~\ref{prop:basis}, \ref{prop:ensemble}, and \ref{prop:histories} have been formally proved from first principles in Lean~4.36.0~\cite{Lean4} with Mathlib~v4.36.0~\cite{Mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the accompanying standalone Apache-2.0 Lake package \code{mott-cycles-3d-lean} (publicly available at \url{https://github.com/takkyu2/mott-cycles-3d-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25577104}). No theorem from the mathematical-physics literature is assumed as an axiom, and no floating-point arithmetic, numerical solver, or external data file enters any proof.

\subsection{Declaration concordance}\label{subsec:concordance}

The standalone specification file \code{Challenge.lean} (559 physical lines, 25,487 bytes) imports only 36 pinned \code{Mathlib.*} submodules, states all 103 model definitions in the \code{Mott} namespace, and places one intentional \code{by sorry} placeholder at each of the thirteen public comparison targets listed in \code{comparator.json}. The proof entry point \code{Solution.lean} (200 physical lines, 10,682 bytes) imports no part of \code{Challenge.lean} and exposes complete proofs built across 373 mathematical modules under \code{Mott/}. Across the published standalone release (400 files totaling 1,701,385 bytes, or 1.62~MiB, excluding \code{.git} and \code{.lake}), there are 378 Lean source files (every file beginning with a \code{module} header), totaling 37,423 physical lines and 1,474,225 bytes, with the longest file being \code{Challenge.lean} at 559 physical lines. Table~\ref{tab:concordance} matches all thirteen comparison targets with the results in this paper.

\begin{table}[htbp]
\centering\footnotesize
\caption{Concordance between the thirteen verified targets in \code{Challenge.lean} / \code{Solution.lean} (namespace \code{Mott}) and the statements in this paper, together with transitive and project-local declaration counts.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}Xrr@{}}
\toprule
Manuscript result & Lean target (\code{Mott.*}) & Primary proof modules & Total & Local\\
\midrule
Prop.~\ref{prop:ensemble}(1) & \code{tag_pair} & \code{Counting} & 9,267 & 8\\
Prop.~\ref{prop:ensemble}(1) & \code{largest_pair} & \code{Counting} & 10,433 & 19\\
Prop.~\ref{prop:basis} & \code{particle_basis} & \code{Occupation}, \code{Hops}, \code{Solution} & 12,662 & 66\\
Prop.~\ref{prop:ensemble}(2) & \code{canonical_ensemble} & \code{Model}, \code{Canonical}, \code{Solution} & 30,084 & 225\\
Prop.~\ref{prop:histories} & \code{joint_histories} & \code{Insertion}, \code{Solution} & 29,676 & 197\\
Thm.~\ref{thm:response} & \code{equilibrium_response} & \code{Winding}, \code{Character}, \code{Curvature} & 35,051 & 242\\
Thm.~\ref{thm:mesh}(1)--(3) & \code{mesh_observables} & \code{Board}, \code{Tilt}, \code{Mesh} & 32,885 & 310\\
Thm.~\ref{thm:activity} & \code{spacetime_activity} & \code{Board}, \code{FilmBound}, \code{StripBound} & 16,135 & 211\\
Thm.~\ref{thm:projection} & \code{canonical_projection} & \code{Decompose}, \code{Toggle}, \code{Charge} & 18,257 & 658\\
Thm.~\ref{thm:charge} & \code{charge_decay} & \code{Core}, \code{Gauge}, \code{Replacement}, \code{ChargeDecay} & 36,499 & 1,140\\
Thm.~\ref{thm:joint-exits} & \code{joint_exits} & \code{Reading}, \code{Reveal}, \code{Entropy}, \code{Switches}, \code{Exit} & 27,675 & 197\\
Thm.~\ref{thm:main}(1),(3) & \code{separation3D} & \code{Thin}--\code{Align}, \code{PinFlux}--\code{Brief}, \code{PhysicalExchange}--\code{Separation} & 42,709 & 5,565\\
Thm.~\ref{thm:main}(1)--(3) & \code{one_body_bound} & \code{Separation}, \code{Schur}, \code{OneBody}, \code{Solution} & 42,866 & 5,589\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Local verification record}\label{subsec:verif-record}

As recorded in \code{docs/Verification.md} of the accompanying package, local mechanical verification was executed on 2026-12-23 UTC on an arm64 macOS~27.2.1 host (10 logical CPUs, 24~GiB RAM, single-threaded Lean workers) in two sequential stages:
\begin{enumerate}
  \item \emph{Single-pass clean build, interface check, and downstream audits (\code{VERIFY_JOBS=2 ./scripts/verify.sh}):} validated toolchain and Mathlib pins, verbatim Apache-2.0 license text, metadata consistency, \code{module} headers, file limits, prohibited tokens, and import-graph acyclicity via \code{scripts/check.py}; compiled \code{Challenge} (13.71~s, 5,242 jobs, expected \code{sorry} warnings solely at the 13 target slots) and \code{Solution} with all 373 \code{Mott/} modules (997.86~s, 6,000 jobs, 374 modules, 0 warnings) from an empty build directory; verified \code{Axioms.lean}, thirteen independently re-elaborated copies of the target statements in a fresh namespace \code{Restated}, the physical-unit conversion for arbitrary \(U > 0\) in \code{scripts/Units.lean}, and exact integer/rational checks on the 27-particle cube (\(L = 3, N = V = 27\)) and two-wire switch counterexample in \code{scripts/finite_checks.py}; and ran \code{scripts/Interface.lean} across separate environments, auditing all 6,986 distinct local kernel declarations in \code{Solution} (5,081 theorems, 1,547 definitions, 116 inductive types, 126 constructors, and 116 recursors; 44,377 transitive declarations total) and confirming body-for-body equality of all 103 model definitions and exact type agreement for all 13 targets. Total wall time was 1,035.65~s (exit~0, peak single-process RSS 3,974,512,640 bytes). Every target depends exclusively on Lean's three standard axioms \code{[propext, Classical.choice, Quot.sound]}.
  \item \emph{Dual-kernel comparator replay (\code{./scripts/compare.sh}):} verified that the committed \code{comparator.json} omits \code{external_kernels}, generated a temporary configuration enabling \code{con-ron --jobs=2 --verified}, and ran \code{lake comparator}. Total wall time was 117.49~s (exit~0, peak single-process RSS 3,155,427,328 bytes), with \code{con-ron} independently accepting all 41,852 exported declarations in approximately 32.22~s, followed by acceptance from Lean's default kernel in approximately 38.66~s.
\end{enumerate}
For the published standalone repository, the SHA-256 digests of the 378 Lean source files and of the 391 verification inputs (378 Lean files plus 13 support, metadata, workflow, reference-output, and script files) are, respectively,
\[
\begin{gathered}
  \text{\small\code{01bfd69f2eec5b13ea746fa68587fcc7c9d862e0f2d0371f11a0a3fc422ebf13}},\\
  \text{\small\code{d2517a0d83c0a09ba47d052d1ff6e0367601f11d474169dd01fb4a854c9cffd6}}.
\end{gathered}
\]
The timed build and comparator logs above were recorded prior to final metadata and documentation alignment; all 378 Lean source files, \code{scripts/verify.sh}, \code{scripts/compare.sh}, \code{comparator.json}, \code{LICENSE}, and the pinned Lake and toolchain manifests remain byte-for-byte unchanged, and the static source, metadata, and manifest audits pass on the published tree.

\par\smallskip\noindent\emph{Scope of verification.}\enspace
The record above reports local self-assessment on macOS rather than hosted Linux registry execution or independent peer review. The English exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.

\end{document}